\documentclass[10pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[skip=0.45\baselineskip plus 2pt,indent=0pt]{parskip}
\usepackage{aliascnt,tikz,etoolbox}
\definecolor{accent}{RGB}{14,86,123}
\newcommand{\shared}[1]{\textcolor{accent}{\boldsymbol{#1}}}
\apptocmd{\thebibliography}{%
  \frenchspacing\hyphenpenalty=10000
  \setlength{\itemsep}{3.5pt}\setlength{\parsep}{0pt}%
  \setlength{\rightskip}{0pt plus 5em}%
  \setlength{\parfillskip}{0pt plus .52\linewidth}}{}{}

\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Detecting planarity with a pair of step graphons},pdfauthor={Xizhi Liu},
  pdfkeywords={Step graphon, homomorphism density, planarity, rank, simple spectrum},pdfsubject={MSC 2020: 05C60, 05C10, 05C50}}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{Corollary}{Corollaries}
\numberwithin{equation}{section}
\DeclareMathOperator{\rank}{rank}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F_2}
\newcommand{\K}{K_{3,3}}
\newcommand{\pl}{\equiv_{\mathrm{pl}}}
\newcommand{\Id}{\mathrm{I}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title{\Large\bfseries Detecting planarity with a pair of step graphons}
\author{Xizhi~Liu\thanks{Email:~\href{mailto:xizhi.liu.ac@gmail.com}{\texttt{xizhi.liu.ac@gmail.com}}.}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We determine the minimum rank and number of steps for pairs of graphons with simple nonzero spectrum whose homomorphism densities agree precisely on planar graphs. The minima are $16$ and $48$, respectively. A single pair $U,W$ attains both and satisfies $t(F,U)>t(F,W)$ for every nonplanar graph $F$. For the lower bounds it suffices that the densities agree on all planar graphs and differ on both $\K$ and $K_5$.
All proofs were obtained by GPT 6.3.
\end{abstract}



\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\intextsep}{9pt plus 1pt minus 2pt}

\section{Introduction}

All graphs are finite and simple unless stated otherwise. Let $\hom(F,G)$ count the homomorphisms from $F$ to $G$. Lov\'asz~\cite{Lovasz1967} proved that these numbers, as $F$ ranges over all graphs, determine $G$ up to isomorphism. Dell, Grohe, and Rattan~\cite{DellGroheRattan2018} asked whether planar graphs $F$ suffice. Man\v cinska and Roberson~\cite{MancinskaRoberson2020} showed that equality of all planar homomorphism counts characterizes quantum isomorphism in the commuting operator model. Together with the examples of Atserias et~al.~\cite{AtseriasEtAl2019}, this gives a negative answer. Cai and Young~\cite{CaiYoung2024} extended the characterization to planar counting problems with real-valued constraints.

Roberson~\cite{Roberson2026} proved that for every nonplanar graph $F$, there are graphs $G$ and $H$ that have the same homomorphism counts from every planar graph but different counts from $F$. Can we choose a single pair $G,H$ for all nonplanar graphs $F$? For simple targets, both counts vanish on every clique larger than both targets. We therefore allow weights on all pairs of vertices, including the diagonal.

A \emph{graphon} is a symmetric measurable function $W\colon[0,1]^2\to[0,1]$. For a graph $F$, we define its \emph{homomorphism density} in $W$ by
\begin{align*}
 t(F,W)\coloneqq\int_{[0,1]^{V(F)}}\prod_{uv\in E(F)}W(x_u,x_v)\prod_{v\in V(F)}dx_v.
\end{align*}
We call $W$ a \emph{step graphon} if $[0,1]$ admits a measurable partition into sets $I_1,\ldots,I_q$ of positive measure such that $W$ is constant almost everywhere on each $I_i\times I_j$. The least such $q$ is the \emph{number of steps} $s(W)$. Write $\mu_i$ for the measure of $I_i$ and $a_{ij}$ for the value of $W$ on $I_i\times I_j$. Then $t(F,W)$ counts homomorphisms into the weighted graph with vertex weights $\mu_i$ and edge weights $a_{ij}$, including loops~\cite{FreedmanLovaszSchrijver2007,LovaszSzegedy2006}. Thus $s(W)$ is the least order of a weighted graph representing $W$ as a step graphon.

The \emph{rank} of $W$ is the dimension of the image of the operator $T_W$ on $L^2[0,1]$ given by
\begin{align*}
 (T_W f)(x)\coloneqq\int_0^1 W(x,y)f(y)\,dy.
\end{align*}
For a step graphon, $T_W$ has matrix $(\sqrt{\mu_i\mu_j}\,a_{ij})_{i,j=1}^q$ on the span of the normalized indicators of the parts and vanishes on its orthogonal complement. Thus $\rank W=\rank(a_{ij})\le s(W)$. If $W$ has finite rank $r$, its spectral decomposition gives an expansion of $t(F,W)$ over edge-colorings of $F$ with $r$ colors (see~\eqref{eq:expand}).

Write $U\pl W$ if $t(F,U)=t(F,W)$ for every planar graph $F$. Since all cycles are planar, $U\pl W$ implies equality of the nonzero eigenvalues with multiplicities~\cite[Theorem~3]{HladkyEtAl2026}, and hence of the ranks. For related results on graphon densities see Borgs, Chayes, and Lov\'asz~\cite{BorgsChayesLovasz2010} for all graphs, Greb\'{\i}k and Rocha~\cite{GrebikRocha2022} for trees, and B\"oker~\cite{Boker2023} for graphs of bounded treewidth.

Ga{\l}{\k a}zka and Wdowicka~\cite[Theorem~6]{GalazkaWdowicka2026} found two simple graphs $G$ and $H$ on $256$ vertices each such that $F$ is planar if and only if $\hom(F,G)=\hom(F,H)>0$. Evaluating these counts amounts to two nonadaptive right queries on $F$~\cite{ChenEtAl2025,tenCateEtAl2025}.

Their construction gives a pair of graphons whose densities agree precisely on the planar graphs. For each $\eps\in\{0,1\}$, take the disjoint union of their looped auxiliary graphs $U_\eps(\K)$ and $U_\eps(K_5)$. Give each of the $6\cdot2^2+5\cdot2^3=64$ vertices weight $1/64$. For connected $F$, the unweighted count into the union is the sum of the two counts. By~\cite[Theorem~4 and the proof of Theorem~6]{GalazkaWdowicka2026}, neither summand increases as $\eps$ changes from $0$ to $1$, and at least one decreases if and only if $F$ is nonplanar. All counts are positive since each target has a loop. Normalizing and multiplying over components gives the assertion.

These graphons have a repeated nonzero eigenvalue. The eight states over a vertex of $K_5$ are sign vectors of length four with prescribed product. Their adjacency submatrix is the identity. On these columns every other row lies in the span of the constant and four coordinate functions, since adjacency tests at most one sign. Extending vectors orthogonal to this span by zeros gives at least $8-5=3$ independent eigenvectors with eigenvalue $1$ for the adjacency matrix, hence $1/64$ for the graphon.

We say that $W$ has \emph{simple nonzero spectrum} if every nonzero eigenvalue of $T_W$ has multiplicity one. Neuen and Seppelt~\cite{NeuenSeppelt2026} showed that for every fixed $g$ there are nonisomorphic graphs with the same homomorphism counts from all graphs of Euler genus at most $g$. Maehara~\cite[Theorem~1]{Maehara2026} proved that the two graphs can be chosen to have simple spectrum. For a related result on multigraphs and the Weisfeiler--Leman algorithm, see Hordan, Dym, and Seppelt~\cite{HordanEtAl2026}.

How small can the rank and the number of steps be for two graphons with simple nonzero spectrum whose densities agree precisely on the planar graphs?

\begin{theorem}\label{thm:main}
There exist step graphons $U$ and $W$ with simple nonzero spectrum and
\begin{align*}
 \rank U=\rank W=16,\qquad s(U)=s(W)=48
\end{align*}
such that for every finite simple graph $F$,
\begin{align}\label{eq:main}
 t(F,U)=t(F,W)\quad\Longleftrightarrow\quad F\text{ is planar}.
\end{align}
We may choose $U$ and $W$ so that $t(F,U)>t(F,W)$ for every nonplanar graph $F$.

Conversely, suppose that $U\pl W$, both graphons have simple nonzero spectrum, and $t(F,U)\ne t(F,W)$ for $F\in\{\K,K_5\}$. Then $\rank U=\rank W\ge16$ and $s(V)\ge48$ for each step graphon $V\in\{U,W\}$.
\end{theorem}

The graphons in \cref{thm:main} can be chosen positive semidefinite and $1/2$-regular, with $48$ equal parts and rational values in $[3/8,5/8]$. The lower bound on the number of steps holds for arbitrary part sizes and does not require equality in the rank bound.

Both lower bounds follow from comparing two edge-colorings, one of $\K$ and one of $K_5$. In \cref{sec:criterion} we recover the contribution of each coloring in the finite-rank case by replacing edges with paths of different lengths and interpolating. Since the nonzero eigenvalues are simple, this isolates an individual eigenfunction on each edge. By \cref{prop:criterion}, $U\pl W$ holds precisely when a single family of operators, one per color, represents the signs relating the corresponding vertex moments.

For each of $\K$ and $K_5$, choose a coloring for which the two summands differ. Identifying operators that differ by a sign, we obtain nine and ten distinct classes, respectively, with at most four in common. At least one additional color is used by neither coloring. For the step bound, each vertex of $\K$ requires at least four parts and each vertex of $K_5$ at least eight. We can save at most four parts at each of at most four vertices of $\K$.

Equality in the step bound forces the four vertices to induce a four-cycle whose edge classes agree with those of a four-cycle in $K_5$ (\cref{cor:cycle}). In the construction we use these cycles twice. We identify their four edge labels, and at each pair of corresponding vertices we realize the four sign assignments for $\K$ among the eight for $K_5$. Thus the same pair attains both bounds,
\begin{align*}
 \rank U=\rank W&=1+9+10-4=16,\\
 s(U)=s(W)&=6\cdot4+5\cdot8-4\cdot4=48.
\end{align*}

\section{An operator characterization of planar indistinguishability}\label{sec:criterion}

We first express homomorphism densities as sums over edge-colorings. Our goal is to characterize $U\pl W$ by a relation at a single vertex, valid for every choice of colors on its incident edges.

\paragraph{The spectral expansion.}
Let $U$ and $W$ be graphons of finite rank with the same simple nonzero spectrum $\{\lambda_1,\ldots,\lambda_r\}$. Write $[r]\coloneqq\{1,\ldots,r\}$. For $V\in\{U,W\}$, choose corresponding real orthonormal eigenfunctions $f^V_1,\ldots,f^V_r$. Then $V(x,y)=\sum_{i\in[r]}\lambda_i f_i^V(x)f_i^V(y)$ almost everywhere. Since $\abs{\lambda_i f_i^V(x)}\le\|V(x,\cdot)\|_2\le1$ almost everywhere, each $f_i^V$ is bounded.

For a word $w$ on $[r]$, put
\begin{align*}
 M_V(w)\coloneqq\int_0^1\prod_{i\in w} f_i^V(x)\,dx,
 \qquad M_V(\varnothing)\coloneqq 1.
\end{align*}
Repeated letters contribute repeated factors. Since the order is immaterial, we also write $M_V(S)$ for a multiset $S$.

We use Szegedy's edge coloring model~\cite[Section~3.1]{Szegedy2007}, keeping the eigenvalues as edge weights. Choosing the $i$th summand of $V(x_u,x_v)$ colors $uv$ with $i$ and contributes $f_i^V$ at each endpoint. For instance, if the three edges at a vertex have colors $i,j,k$, integration at this vertex contributes
\begin{align*}
 \int_0^1 f_i^V(x)f_j^V(x)f_k^V(x)\,dx=M_V(i,j,k).
\end{align*}
For a coloring $c\colon E(F)\to[r]$, let $S_c(v)$ be the multiset of colors at $v$. Integrating at every vertex gives
\begin{align}\label{eq:expand}
 t(F,V)=\sum_{c\colon E(F)\to[r]}\bigg(\prod_{e\in E(F)}\lambda_{c(e)}\bigg)m_V(F,c),
 \qquad m_V(F,c)\coloneqq\prod_{v\in V(F)}M_V(S_c(v)).
\end{align}
The sign chosen for each eigenfunction does not affect $m_V(F,c)$, since each edge contributes a factor at both endpoints.

\paragraph{Recovering individual colorings.}
Equality of the two sums in~\eqref{eq:expand} for a fixed $F$ need not imply equality term by term. For a planar $F$ we can also test every subdivision of $F$. Lov\'asz and Szegedy~\cite{LovaszSzegedy2009} replaced an edge by a linear combination of paths for a fixed weighted graph. Maehara~\cite[Lemma~12]{Maehara2026} used subdivisions to recover each spectral labeling for finite graphs. Here the eigenspace of each nonzero eigenvalue is one-dimensional, so the same interpolation recovers the product of vertex moments.

\begin{lemma}\label{lem:colors}
If $U\pl W$, then $m_U(F,c)=m_W(F,c)$ for every edge-coloring of every loopless planar multigraph $F$. In particular, $M_U(S)^2=M_W(S)^2$ for every multiset $S$.
\end{lemma}

\begin{proof}
Replace each edge $e$ by a path of length $\ell_e\ge2$ with fresh internal vertices. The new graph is simple and planar. Integrating over the internal vertices of a path of length $\ell$ from $x$ to $y$ gives
\begin{align*}
 \sum_{j\in[r]}\lambda_j^\ell f_j^V(x)f_j^V(y).
\end{align*}
For each $i\in[r]$, the polynomial
\begin{align*}
 p_i(z)\coloneqq \frac{z^2}{\lambda_i^2}\prod_{j\in[r]\setminus\{i\}}\frac{z-\lambda_j}{\lambda_i-\lambda_j}
\end{align*}
satisfies $p_i(\lambda_j)=\one_{\{i=j\}}$ and has no constant or linear term. For each edge of color $i$, take the linear combination of paths with coefficient $[z^\ell]p_i(z)$ for length $\ell$. By multilinearity, this leaves exactly $f_i^V(x)f_i^V(y)$ on that edge. Hence $m_U(F,c)$ and $m_W(F,c)$ are the same linear combination of the corresponding planar graph densities and are equal.

For the second assertion, take two vertices joined by $\abs{S}$ parallel edges whose colors form $S$.
\end{proof}

\paragraph{Representing the signs.}
For $M_U(w)\ne0$, write $\sigma(w)\coloneqq M_W(w)/M_U(w)$. If $U\pl W$, then $\sigma(w)\in\{-1,1\}$ by \cref{lem:colors}. Could we assign a sign to each color so that $\sigma(w)$ is the product of the signs of its letters? For every coloring with $m_U(F,c)\ne0$, the vertex signs would then multiply to $1$, since each edge occurs twice. The same cancellation works for pairwise commuting involutions. In either case the two densities would agree on every graph. Thus to distinguish even one nonplanar graph we need noncommuting labels.

To represent all the signs simultaneously, we adapt the solution group construction of Cleve, Liu, and Slofstra~\cite{CleveEtAl2017} for the linear system games studied by Cleve and Mittal~\cite{CleveMittal2014}.

\begin{lemma}\label{lem:operators}
If $U\pl W$, then there are self-adjoint involutions $A_1,\ldots,A_r$ on a common nonzero Hilbert space such that for every word $w=i_1\cdots i_k$ with $M_U(w)\ne0$,
\begin{align}\label{eq:sign}
 A_{i_1}\cdots A_{i_k}=\sigma(w)\Id.
\end{align}
Moreover, the operators in every such word commute pairwise.
\end{lemma}

\begin{proof}
We introduce a central involution $J$ to represent the sign $-1$. Our goal is to show that the defining relations do not force $J=1$. Otherwise, the cancellations proving this identity would give a planar multigraph contradicting \cref{lem:colors}. We use the planar form of the van Kampen lemma as in Slofstra~\cite[Proposition~6.5]{Slofstra2020} and Paddock et~al.~\cite[Lemma~4.3]{PaddockEtAl2023}.

Let $\Gamma_0$ be the free product of $r$ groups of order two with generators $g_1,\ldots,g_r$. For $w=i_1\cdots i_k$ with $M_U(w)\ne0$, put $w(g)\coloneqq g_{i_1}\cdots g_{i_k}$ and choose $b(w)\in\{0,1\}$ with $\sigma(w)=(-1)^{b(w)}$. Let $\Gamma$ be the quotient of $\Gamma_0\times\langle J\rangle$, where $J$ has order two, by the relations $w(g)=J^{b(w)}$.

Suppose that $J=1$ in $\Gamma$. Then $J$ is a finite product of conjugates of the relators $w(g)J^{b(w)}$ and their inverses in the direct product. Reversing a word gives its inverse in $\Gamma_0$ and preserves its sign. Projecting onto the two factors, we obtain words $u_a,w_a$, $a\in[m]$, such that
\begin{align*}
 \prod_{a=1}^m u_a(g)w_a(g)u_a(g)^{-1}=1\ \text{ in }\Gamma_0,
 \qquad \prod_{a=1}^m\sigma(w_a)=-1.
\end{align*}
Thus the concatenation of the words $u_aw_au_a^{-1}$ reduces to the empty word by successively deleting two equal consecutive letters.

Place the letters of the concatenated word on a line in order and pair them above the line in the order of deletion. These arcs do not cross, since all letters between two paired letters have already been deleted. Below the line join the letters of each $w_a$ to a vertex $v_a$ and pair those of $u_a$ with their copies in $u_a^{-1}$ by nested arcs (see \cref{fig:words}). Color each edge by the letter at an endpoint on the line.

\begin{figure}[!htbp]
\setlength{\abovecaptionskip}{5pt}
\centering
\begin{tikzpicture}[x=.568cm,y=.90cm,font=\small,line width=.57pt,line cap=round]
  \foreach \a/\b/\h in {7/8/.49,6/9/.88,5/10/1.23,4/11/1.58,
                         15/16/.49,14/17/.88,13/18/1.23,12/19/1.58,
                         3/20/2.24,2/21/2.57,1/22/2.90,0/23/3.23}
    \draw[black!76] (\a,0) .. controls (\a,\h) and (\b,\h) .. (\b,0);
  \foreach \o/\n in {0/1,8/2,16/3}{
    \begin{scope}[shift={(\o,0)}]
      \foreach \a/\b/\h in {0/7/-2.12,1/6/-1.60}
        \draw[black!65,line width=.6pt] (\a,0) .. controls (\a,\h) and (\b,\h) .. (\b,0);
      \foreach \i in {2,3,4,5} \draw[accent,line width=.86pt] (\i,0)--(3.5,-.70);
      \fill[accent] (3.5,-.70) circle[radius=1.8pt];
      \node[inner sep=1pt,below=1pt,text=accent] at (3.5,-.70) {$v_{\n}$};
    \end{scope}
  }
  \foreach \a [count=\k from 0] in {d,e,a,b,c,f,e,d,d,e,f,c,g,h,e,d,d,e,h,g,b,a,e,d}
     \node[fill=white,inner sep=1pt,text depth=1.5pt,text height=6pt] at (\k,0) {$\a$};
\end{tikzpicture}
\caption{A cancellation with $u_1=u_2=u_3=de$ and $w_1=abcf$, $w_2=fcgh$, $w_3=hgba$. Each letter is a vertex of degree two and $v_a$ contributes $M_V(w_a)$.}
\label{fig:words}
\end{figure}

In this loopless planar multigraph, each vertex on the line has moment $M_V(i,i)=1$ for its color $i$. Thus the two products of vertex moments are nonzero with ratio $\prod_a\sigma(w_a)=-1$, contradicting \cref{lem:colors}.

In the left regular representation of $\Gamma$ on $\ell^2(\Gamma)$, the $(-1)$-eigenspace of $J$ contains $\delta_1-\delta_J$ and is invariant under $\Gamma$ since $J$ is central. The restrictions of the $g_i$ to this space are self-adjoint involutions satisfying~\eqref{eq:sign}. Finally, any two letters in $w$ can be brought next to each other. Interchanging them preserves both moments, so canceling the other factors in~\eqref{eq:sign} gives commutativity.
\end{proof}

\paragraph{Planarity and cancellation.}
By Arkhipov~\cite[Theorem~21]{Arkhipov2012}, a connected graph is nonplanar if and only if its edges can be labeled by self-adjoint involutions that commute at each vertex $v$ and multiply there to $\sigma_v\Id$, where $\sigma_v\in\{-1,1\}$ and $\prod_v\sigma_v=-1$. His proof of the planar direction~\cite[Theorem~22]{Arkhipov2012} only needs the product in cyclic order.

\begin{lemma}\label{lem:sign}
Assign an involution $B_e$ on a common nonzero Hilbert space to each edge $e$ of a plane multigraph. Suppose that at every vertex $v$ the product in clockwise order is $\sigma_v\Id$ with $\sigma_v\in\{-1,1\}$, counting a loop twice. Then $\prod_v\sigma_v=1$.
\end{lemma}

\begin{proof}
Moving the first factor of a product of involutions to the end conjugates the product by that factor. Thus cyclic shifts preserve any scalar multiple of $\Id$. To contract a nonloop edge $e=uv$, rotate the lists to read $B B_e$ and $B_e C$. The new clockwise product is $BC=\sigma_u\sigma_v\Id$. Contract a spanning tree in each component, keeping both occurrences of each loop (see \cref{fig:contract}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line width=.62pt,line cap=round,
  vertex/.style={circle,inner sep=1.7pt,fill=black}]
\coordinate (u) at (-.86,0); \coordinate (v) at (.86,0);
\coordinate (w) at (5.2,0);
\foreach \p/\q/\offset in {u/v/0,w/w/5.2}{
 \begin{scope}[xshift=\offset cm]
  \draw (\p)--(-1.72,-.57) node[left,inner sep=1.5pt] {$B_1$};
  \draw (\p)--(-1.72,.57) node[left,inner sep=1.5pt] {$B_2$};
  \draw (\q)--(1.72,.57) node[right,inner sep=1.5pt] {$C_1$};
  \draw (\q)--(1.72,-.57) node[right,inner sep=1.5pt] {$C_2$};
 \end{scope}
}
\draw[accent,line width=1.25pt] (u)--node[above,text=black] {$B_e$} (v);
\node[vertex,label=below:$u$] at (u) {};
\node[vertex,label=below:$v$] at (v) {};
\node[vertex] at (w) {};
\node at (2.6,0) {$\longrightarrow$};
\node at (0,-1.07) {$B_1 B_2 B_e \quad B_e C_1 C_2$};
\node at (5.2,-1.07) {$B_1 B_2 C_1 C_2$};
\begin{scope}[xshift=8.53cm]
 \foreach \k/\a in {0/X,1/Y,2/Z,3/Z,4/Y,5/X}
      \node at (.565*\k,-.36) {$\a$};
 \foreach \k/\htop in {0/1.38,1/.87,2/.38}
   \draw[draw=accent,line width=.75pt] (.565*\k,-.13)
          .. controls (.565*\k,\htop) and ({.565*(5-\k)},\htop) .. ({.565*(5-\k)},-.13);
 \node at (1.4125,-1.07) {$X Y Z^2 Y X=\Id$};
\end{scope}
\end{tikzpicture}
\caption{Contracting $e$ preserves the clockwise order of the remaining factors. The arcs on the right pair the two occurrences of each loop in a possible final list. We cancel $Z^2$, then $Y^2$, then $X^2$.}
\label{fig:contract}
\end{figure}

At each remaining vertex, planarity ensures that the two occurrences of each loop form a noncrossing pairing in the cyclic order. Some pair is consecutive whenever the list is nonempty. Canceling such pairs until the list is empty shows that the signs in each component multiply to $1$.
\end{proof}

We can now state the criterion in a form that includes the zero moments.

\begin{proposition}\label{prop:criterion}
Let $U$ and $W$ be graphons of finite rank with the same simple nonzero spectrum, and choose the corresponding real orthonormal eigenfunctions in the same order. Then $U\pl W$ if and only if there are self-adjoint involutions $A_1,\ldots,A_r$ on a common nonzero Hilbert space such that for every word $w=i_1\cdots i_k$ on $[r]$,
\begin{align}\label{eq:criterion}
 M_U(w)A_{i_1}\cdots A_{i_k}=M_W(w)\Id.
\end{align}
\end{proposition}

\begin{proof}
Suppose that $U\pl W$. By \cref{lem:colors}, the two moments vanish together. For nonzero moments, \cref{lem:operators} gives~\eqref{eq:criterion}.

Conversely, assume~\eqref{eq:criterion}. The product of the operators is unitary, so $\abs{M_U(w)}=\abs{M_W(w)}$ for every $w$. Fix a plane graph $F$ and a coloring $c$. If $m_U(F,c)=0$, then $m_W(F,c)=0$. Otherwise, read the colors at each vertex $v$ in clockwise order. By~\eqref{eq:criterion}, the corresponding product of the $A_{c(e)}$ is $\sigma(S_c(v))\Id$ with $\sigma(S_c(v))\in\{-1,1\}$. Applying \cref{lem:sign} gives
\begin{align*}
 m_W(F,c)=m_U(F,c)\prod_{v\in V(F)}\sigma(S_c(v))=m_U(F,c).
\end{align*}
Summing over $c$ in~\eqref{eq:expand} proves $U\pl W$.
\end{proof}

\section{The lower bounds}

Assume the hypotheses of the converse of \cref{thm:main}. The common rank $r$ is positive since the densities differ on $\K$. If $r$ is infinite, neither graphon is a step graphon and both bounds follow. We may thus assume that $r$ is finite and fix $A_1,\ldots,A_r$ as in \cref{prop:criterion}. By the argument at the end of the proof of \cref{lem:operators}, the operators in any word with nonzero moment commute pairwise.

\begin{samepage}
Let $P$ and $Q$ be disjoint copies of $\K$ and $K_5$, respectively. By~\eqref{eq:expand}, for each $D\in\{P,Q\}$ there is a coloring $c_D$ with $m_U(D,c_D)\ne m_W(D,c_D)$. By~\eqref{eq:criterion} the two products have the same absolute value, so both are nonzero and
\begin{align}\label{eq:negative}
 \prod_{v\in V(D)}\sigma(S_{c_D}(v))=-1.
\end{align}
\end{samepage}

\paragraph{The rank.}
Label each edge $e$ of $D$ by $B_e\coloneqq A_{c_D(e)}$. Replacing an operator by its negative preserves all its commutation relations. We therefore identify operators that differ by a sign. Let $\mathcal G$ be the group generated by $A_1,\ldots,A_r$ and $-\Id$. For $B\in\mathcal G$ let $[B]$ denote its image in $\mathcal G/\{\Id,-\Id\}$. We call $[B_e]$ the \emph{class} of $e$. Commutation always refers to the operators themselves.

The graphs $P$ and $Q$ have nine and ten edges, respectively. To bound the number of colors from below, we need to know how many edge classes the two colorings can have in common.

\begin{lemma}\label{lem:overlap}
In each of $P$ and $Q$, two distinct edges have commuting labels if and only if they meet. Within each graph the edge classes are nontrivial and pairwise distinct. At most four classes occur in both graphs, and at most two of them occur at any vertex of $Q$.
\end{lemma}

\begin{proof}
The labels at a vertex commute by \cref{lem:operators}. For disjoint edges $e,e'$ we use the single-crossing argument of Paddock, Russo, Silverthorne, and Slofstra~\cite[Lemma~4.4]{PaddockEtAl2023}. Under~\eqref{eq:negative} their result gives the stronger relation $B_eB_{e'}=-B_{e'}B_e$. Each of $P$ and $Q$ has a drawing with just one crossing (see \cref{fig:crossing}). Since the automorphism group of each graph is transitive on pairs of disjoint edges, we may assume that $e$ and $e'$ cross. If their labels $A$ and $B$ commute, make the crossing a vertex and give both pieces of each edge its original label. The new product is $ABAB=\Id$, contradicting \cref{lem:sign} and~\eqref{eq:negative}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
   base/.style={draw=black!76,line width=.54pt},
   first/.style={draw=accent,line width=1.12pt},
   second/.style={draw=black,line width=.93pt,dash pattern=on 3pt off 1.9pt},
   vertex/.style={circle,inner sep=1.62pt,fill=black}]
\foreach \offset/\which in {0/1,4.05/2,8.0/3,11.45/4}{
 \begin{scope}[xshift=\offset cm]
 \coordinate (nw) at (-.84,.68); \coordinate (ne) at (.84,.68);
 \coordinate (sw) at (-.84,-.68); \coordinate (se) at (.84,-.68);
 \ifnum\which=1
   \coordinate (l) at (-1.46,0); \coordinate (r) at (1.46,0);
   \draw[base] (l)--(nw)--(ne)--(r)--(se)--(sw)--cycle;
   \draw[base] (l) .. controls (-1.68,1.82) and (1.68,1.82) .. (r);
   \foreach \x in {l,r} \node[vertex] at (\x) {};
   \node at (0,-1.10) {$\K$};
 \fi
 \ifnum\which=2
   \coordinate (t) at (0,1.38);
   \draw[base] (nw)--(ne)--(se)--(sw)--cycle (nw)--(t)--(ne);
   \draw[base] (sw) .. controls (-1.88,-.13) and (-1.48,1.38) .. (t)
                     .. controls (1.48,1.38) and (1.88,-.13) .. (se);
   \node[vertex] at (t) {};
   \node at (0,-1.10) {$K_5$};
 \fi
 \ifnum\which=4
   \draw[second] (sw)--(ne);
   \draw[first] (nw)--(se);
   \node[vertex,inner sep=2.15pt] at (0,0) {};
   \node at (-.37,.61) {$A$}; \node at (.37,.61) {$B$};
   \node at (-.37,-.61) {$B$}; \node at (.37,-.61) {$A$};
   \node at (0,-1.10) {$ABAB$};
 \else
   \draw[second] (sw)--(ne);
   \draw[first,preaction={draw=white,line width=3.8pt}] (nw)--(se);
   \node at (-.34,.50) {$A$}; \node at (.34,.50) {$B$};
 \fi
 \ifnum\which=3
   \node at (0,-1.10) {$\Id$};
   \node at (1.725,0) {$\longrightarrow$};
 \fi
 \foreach \x in {nw,ne,sw,se} \node[vertex] at (\x) {};
 \end{scope}
}
\end{tikzpicture}
\caption{Drawings of $\K$ and $K_5$ with a single crossing. If $A$ and $B$ commute, making the crossing a vertex contributes $ABAB=\Id$ and preserves all the original signs.}
\label{fig:crossing}
\end{figure}

Every edge is disjoint from some other edge, so no label is scalar. Disjoint edges cannot have the same class. For two incident edges there is a third edge meeting exactly one of them, so their classes are also distinct.

Suppose that three edges at a vertex of $Q$ have classes occurring in $P$. The corresponding edges of $P$ meet pairwise and hence form a full star, since $P$ is triangle-free and cubic. By~\eqref{eq:criterion}, the product of their three classes is trivial. The product of all four classes at the vertex of $Q$ is also trivial, forcing the fourth class to be trivial, a contradiction.

Thus the edges of $Q$ whose classes occur in $P$ form a graph of maximum degree at most two. If there are five such edges, they form a five-cycle. The corresponding five edges of $P$ each meet exactly two of the others, and no three meet pairwise. Hence they also form a five-cycle, contradicting bipartiteness.
\end{proof}

\begin{proposition}\label{prop:rank}
We have $\rank U=\rank W\ge16$.
\end{proposition}

\begin{proof}
By \cref{lem:overlap}, the two colorings use at least $9+10-4=15$ nontrivial classes. Each color has just one class, so these require at least $15$ distinct colors.

Since $U$ is nonnegative and has positive rank,~\eqref{eq:expand} gives
\begin{align*}
 0<t(K_2,U)=\sum_{i\in[r]}\lambda_i M_U(i)^2.
\end{align*}
Thus $M_U(i)\ne0$ for some $i$. Applying~\eqref{eq:criterion} to this one-letter word gives $A_i=\pm\Id$. The color $i$ occurs in neither graph, giving $r\ge1+9+10-4=16$.
\end{proof}

\paragraph{The number of steps.}
Suppose that $V\in\{U,W\}$ is a step graphon. Fix a partition into $s(V)$ parts. Each $f_i^V$ belongs to the image of $T_V$, so we may take it to be constant on each part. For $S\subseteq[r]$, let
\begin{align*}
 \Omega_S\coloneqq\{x\in[0,1]\colon \{i\in[r]\colon f_i^V(x)\ne0\}=S\}
\end{align*}
be the union of the parts with support $S$. We consider only sets $\Omega_S$ of positive measure. For $i,j\in S$ we have $M_V(i,i,j,j)>0$, so $A_i$ and $A_j$ commute. Thus $L_S\coloneqq\langle[A_i]\colon i\in S\rangle$ is an elementary abelian $2$-group, which we view as a vector space over $\F$.

\begin{lemma}\label{lem:parts}
If $\dim_{\F}L_S=d$, then $\Omega_S$ contains at least $2^d$ parts.
\end{lemma}

\begin{proof}
Choose $I\subseteq S$ such that the classes $[A_i]$, $i\in I$, form a basis of $L_S$. We claim that the $2^d$ functions $\prod_{i\in R}f_i^V$, $R\subseteq I$, are pairwise orthogonal on $\Omega_S$.

For each $i$, the function $g_i\coloneqq(f_i^V)^2$ takes only finitely many values. Choose a polynomial $q_i$ with $q_i(0)=0$ and $q_i(t)=1$ for every positive value $t$ of $g_i$. Then
\begin{align*}
 \one_{\Omega_S}=\prod_{i\in S} q_i(g_i)\prod_{i\in[r]\setminus S}\big(1-q_i(g_i)\big).
\end{align*}

For distinct $R,T\subseteq I$, expand
\begin{align*}
 \int_0^1\one_{\Omega_S}(x)\prod_{i\in R}f_i^V(x)\prod_{i\in T}f_i^V(x)\,dx
\end{align*}
as a linear combination of moments. In each word put the factors coming from the squares in consecutive pairs. Their operators cancel, and the remaining product has class $\prod_{i\in R\triangle T}[A_i]\ne1$ by independence. By~\eqref{eq:criterion}, a word with nonzero moment has scalar operator product. Hence each moment in the expansion vanishes. All $2^d$ functions are nonzero on $\Omega_S$ and constant on its parts. The space of functions constant on those parts therefore has dimension at least $2^d$.
\end{proof}

Let $G_x$ and $H_i$ be the subgroups generated by the edge classes at $x\in V(P)$ and $i\in V(Q)$, respectively. The classes on each star have product $1$ by~\eqref{eq:criterion}. No proper nonempty subset has product $1$, since by taking complements it suffices to consider one or two edges and apply \cref{lem:overlap}. Thus the three classes at $x$ and the four classes at $i$ each satisfy exactly one nontrivial dependence. In particular,
\begin{align*}
 \dim_{\F}G_x=2\qquad\text{and}\qquad \dim_{\F}H_i=3.
\end{align*}
Since each star has a nonzero moment, we can assign its center to some $\Omega_S$ with $S$ containing all colors of the star. Fix such an assignment. Two vertices of the same graph must be assigned to distinct sets, since their stars contain a pair of disjoint edges and all operators indexed by $S$ commute. By \cref{lem:parts}, each vertex of $P$ requires at least $2^2=4$ parts and each vertex of $Q$ at least $2^3=8$.

Call $x\in V(P)$ and $i\in V(Q)$ \emph{paired} if they are assigned to the same $\Omega_S$. In this case $L_S$ contains both $G_x$ and $H_i$. Separately the two vertices require at least $4+8=12$ parts. Pairing them can save up to four parts if $G_x\subseteq H_i$. Otherwise their combined span has dimension at least four, and \cref{lem:parts} requires at least sixteen parts.

Let $X$ consist of the vertices $x$ paired with some $i$ for which $G_x\subseteq H_i$, and put $\phi(x)\coloneqq i$ for $x\in X$. Then $\phi\colon X\to V(Q)$ is injective. Let $a\coloneqq\abs{X}$ and let $b$ count the pairs with $G_x\nsubseteq H_i$.

\begin{proposition}\label{prop:steps}
We have $s(V)\ge64-4a+4b\ge48$.
\end{proposition}

\begin{proof}
There are $6-a-b$ unpaired vertices of $P$ and $5-a-b$ of $Q$. Summing over the unpaired vertices and the two types of pairs gives
\begin{align}\label{eq:count}
 s(V)&\ge 4(6-a-b)+8(5-a-b)+8a+16b\notag\\
     &=64-4a+4b.
\end{align}

To bound $a$, we show that for distinct $i,j\in V(Q)$,
\begin{align}\label{eq:intersection}
 H_i\cap H_j=\{1,[B_{ij}]\}.
\end{align}
To prove~\eqref{eq:intersection}, let $x,y,z$ be the other vertices of $Q$. Since $[B_{ix}][B_{iy}][B_{iz}]=[B_{ij}]$, these three factors generate $H_i$. The empty and full products give the classes in~\eqref{eq:intersection}. Each representative of a class in $H_j$ commutes with all labels at $j$. By \cref{lem:overlap}, $B_{ix}$ fails to commute with $B_{jy}$, and $B_{ix}B_{iy}$ with $B_{jx}$, since $B_{jx}$ commutes with exactly the first factor. By symmetry this excludes all singletons and pairs.

For every edge $xy$ of $P[X]$, its nontrivial class belongs to $G_x\cap G_y\subseteq H_{\phi(x)}\cap H_{\phi(y)}$. Thus
\begin{align}\label{eq:forced}
 [B_{xy}]=[B_{\phi(x)\phi(y)}].
\end{align}
If $a\ge5$, then five vertices of $X$ induce a $K_{2,3}$. Its six edges give six distinct classes common to $P$ and $Q$, contradicting \cref{lem:overlap}. Hence $a\le4$, and~\eqref{eq:count} gives $s(V)\ge48$.
\end{proof}

\paragraph{The equality case.}
The proof of \cref{prop:steps} also determines which four stars of $P$ can share parts with stars of $Q$ when $s(V)=48$.

\begin{corollary}\label{cor:cycle}
If $s(V)=48$, then exactly seven sets $\Omega_S$ have positive measure. Five consist of eight parts each and two consist of four parts each. The four vertices of $P$ assigned to sets also used by $Q$ induce a four-cycle. Its edges have the same classes as the corresponding edges of a four-cycle in $Q$.
\end{corollary}

\begin{proof}
By~\eqref{eq:count}, $48\ge64-4a+4b\ge48$. Since $a\le4$, we have $a=4$ and $b=0$. Each contribution in~\eqref{eq:count} attains its lower bound, and no set $\Omega_S$ of positive measure is unused. The four vertices of $X$ induce either $K_{1,3}$ or $K_{2,2}$ (see \cref{fig:overlap}). In the first case,~\eqref{eq:forced} gives three edges at a vertex of $Q$ with classes occurring in $P$, contrary to \cref{lem:overlap}. The second case gives the desired four-cycles by~\eqref{eq:forced}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,
  dot/.style={circle,fill=black,inner sep=1.85pt},
  common/.style={draw=accent,line width=1.25pt},
  star/.style={draw=black!78,line width=1.03pt,densely dashed}]
  \begin{scope}
   \foreach \y in {-.79,0,.79} {
       \draw[star] (-1,0)--(1,\y);
       \node[dot] at (1,\y) {};
   }
   \node[dot] at (-1,0) {};
   \node at (0,-1.28) {$K_{1,3}$};
   \node at (0,-1.78) {Three edges at one vertex};
  \end{scope}
  \begin{scope}[xshift=5.13cm]
    \draw[common] (-1,.70) rectangle (1,-.70);
    \foreach \x in {-1,1} \foreach \y in {-.70,.70} \node[dot] at (\x,\y) {};
    \node at (0,-1.28) {$K_{2,2}$};
    \node at (0,-1.78) {Four common classes};
  \end{scope}
  \begin{scope}[xshift=10.24cm]
    \draw[common] (-1,.70) rectangle (1,-.70);
    \draw[star] (-1,.70)--(0,0)--(1,-.70);
    \foreach \x in {-1,1} \foreach \y in {-.70,.70} \node[dot] at (\x,\y) {};
    \node[dot] at (0,0) {};
    \node at (0,-1.28) {$K_{2,3}$};
    \node at (0,-1.78) {Six common classes};
  \end{scope}
\end{tikzpicture}
\caption{By~\eqref{eq:forced} each edge of $P[X]$ gives a common class. On four vertices, $P[X]$ is either $K_{1,3}$ or $K_{2,2}$. Adding a fifth vertex to the four-cycle forces two further common classes.}
\label{fig:overlap}
\end{figure}

\section{The construction}

By \cref{cor:cycle}, equality in the step bound forces a four-cycle in $P$ to correspond to one in $Q$. We use these cycles in two ways. Identifying the four pairs of edge labels saves four eigenfunctions. At each pair of corresponding vertices, the two common labels allow us to realize both stars on the same eight parts.

\paragraph{The operator labels.}
We use the magic square and the magic pentagram of Mermin and Peres~\cite{Mermin1990,Peres1991} as in Arkhipov~\cite[Figures~II.2 and~II.3]{Arkhipov2012}.

Let $\{e_{\mathbf b}\colon\mathbf b\in\{0,1\}^3\}$ be the standard basis of $\R^8$. For $i\in[3]$ let $X_i$ flip the $i$th bit of the index of a basis vector and let $Z_ie_{\mathbf b}=(-1)^{b_i}e_{\mathbf b}$. All six matrices square to $\Id$. Matrices on different coordinates commute, and $X_i Z_i=-Z_i X_i$. Put
\begin{align*}
 D\coloneqq (Z_1X_2)(X_1Z_2)=-Z_1Z_2X_1X_2.
\end{align*}
The rows and columns on the left below give the stars of $P$. The rows on the right give the stars of $Q$, with the unique common label of two rows on the edge joining the corresponding vertices.
\begin{align}\label{eq:labels}
 \begin{array}{c|ccc}
   &c_1&c_2&c_3\\ \hline
 r_1 &\shared{Z_1} & \shared{Z_2} & Z_1Z_2\\
 r_2 &\shared{X_2} & \shared{X_1} & X_1X_2\\
 r_3 &Z_1X_2 & X_1Z_2 & D
 \end{array}
 \qquad\qquad
 \begin{array}{c|cccc}
 p_1 &\shared{X_1}& \shared{X_2}& X_3& X_1X_2X_3\\
 p_2 &\shared{X_1}& \shared{Z_2}& Z_3& X_1Z_2Z_3\\
 p_3 &\shared{Z_1}& \shared{X_2}& Z_3& Z_1X_2Z_3\\
 p_4 &\shared{Z_1}& \shared{Z_2}& X_3& Z_1Z_2X_3\\
 p_5 &X_1X_2X_3& X_1Z_2Z_3& Z_1X_2Z_3& Z_1Z_2X_3
 \end{array}
\end{align}
As shown in \cref{fig:cycles}, the labels $Z_1,X_2,X_1,Z_2$ occur in this cyclic order on a four-cycle in each graph.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
   light/.style={draw=black!72,line width=.58pt},
   vertex/.style={circle,fill=black,inner sep=1.8pt},
   negative/.style={circle,draw=black,fill=white,inner sep=3.55pt,line width=.75pt},
   common/.style={draw=accent,line width=1.34pt},
   lab/.style={inner sep=2.2pt,text=accent}]
\foreach \offset/\which in {0/1,7.22/2}{
 \begin{scope}[xshift=\offset cm]
 \coordinate (nw) at (-1.35,.85); \coordinate (ne) at (1.35,.85);
 \coordinate (sw) at (-1.35,-.85); \coordinate (se) at (1.35,-.85);
 \coordinate (l) at (-2.85,0); \coordinate (r) at (2.85,0);
 \ifnum\which=1
    \draw[light] (l)--(nw) (r)--(ne);
    \draw[light] (l) .. controls (-2.85,2.53) and (2.85,2.53) .. (r);
    \draw[light] (l) .. controls (-2.85,-1.95) and (-1.5,-2.62) .. (0,-1.73)
                .. controls (.64,-1.35) and (1.16,-1.25) .. (se);
    \draw[light,preaction={draw=white,line width=3.6pt}]
         (r) .. controls (2.85,-1.95) and (1.5,-2.62) .. (0,-1.73)
                .. controls (-.64,-1.35) and (-1.16,-1.25) .. (sw);
    \node[negative] at (l) {}; \node[vertex] at (l) {}; \node[vertex] at (r) {};
    \node[left=4.5pt] at (l) {$c_3$}; \node[right=1pt] at (r) {$r_3$};
    \node[above=1pt] at (nw) {$r_1$}; \node[above=1pt] at (ne) {$c_1$};
    \node[below left=-1pt] at (sw) {$c_2$}; \node[below right=-1pt] at (se) {$r_2$};
    \node at (0,-2.38) {$\K$};
 \else
    \draw[light] (ne)--(r)--(se);
    \draw[light] (nw) .. controls (-1.28,2.52) and (2.85,2.1) .. (r)
                      .. controls (2.85,-2.1) and (-1.28,-2.52) .. (sw);
    \draw[light] (nw)--(se);
    \draw[light,preaction={draw=white,line width=3.6pt}] (sw)--(ne);
    \node[negative] at (r) {}; \node[vertex] at (r) {};
    \node[right=4.5pt] at (r) {$p_5$};
    \node[left=1pt] at (nw) {$p_4$}; \node[above=1pt] at (ne) {$p_3$};
    \node[left=1pt] at (sw) {$p_2$}; \node[below=1pt] at (se) {$p_1$};
    \node at (0,-2.38) {$K_5$};
 \fi
 \draw[common] (nw)--node[lab,below] {$Z_1$} (ne)
      --node[lab,left] {$X_2$} (se)--node[lab,above] {$X_1$} (sw)
      --node[lab,right] {$Z_2$} cycle;
 \foreach \x in {nw,ne,sw,se} \node[vertex] at (\x) {};
 \end{scope}
}
\end{tikzpicture}
\caption{The bold cycles share four labels. Here $r_i,c_j$ index the rows and columns on the left of~\eqref{eq:labels}, and $p_i$ the rows on the right. The circled vertices have sign $-1$.}
\label{fig:cycles}
\end{figure}

All labels are self-adjoint involutions. At each vertex $v$ the incident labels commute and multiply to $\eta_v\Id$, where $\eta_v=-1$ at $c_3,p_5$ and $\eta_v=1$ elsewhere.

Indeed, in the last row and column of the square, interchanging the first two labels introduces two minus signs. Their product is $D$ in the row and $-D$ in the column. In the last row on the right, any two labels anticommute in two coordinates and hence commute. The first two multiply to $X_2Z_2X_3Z_3$ and the last two to $X_2Z_2Z_3X_3$. These products are negatives of each other and square to $\Id$.

\paragraph{The 48 sign assignments.}
Number the distinct operators in~\eqref{eq:labels} as $A_1,\ldots,A_{15}$ according to~\eqref{eq:indices}. The shared labels are $A_3=X_2$, $A_4=Z_2$, $A_5=X_1$, and $A_{11}=Z_1$. At each vertex $v$ the incident indices are distinct, so they form a set $S_v$. The last two columns on the right show how to realize four stars of $P$ in the rows of $Q$.
\begin{align}\label{eq:indices}
 \begin{array}{c|ccc}
   &c_1&c_2&c_3\\ \hline
 r_1 &\shared{11}&\shared{4}&14\\
 r_2 &\shared{3}&\shared{5}&6\\
 r_3 &12&8&10
 \end{array}
 \qquad\qquad
 \begin{array}{c|cccc|cc}
  &\multicolumn{4}{c|}{\text{star in } Q}&\text{extra index}&\text{star in } P\\ \hline
 p_1 &\shared{5}&\shared{3}&1&7&6&r_2\\
 p_2 &\shared{5}&\shared{4}&2&9&8&c_2\\
 p_3 &\shared{11}&\shared{3}&2&13&12&c_1\\
 p_4 &\shared{11}&\shared{4}&1&15&14&r_1\\
 p_5 &7&9&13&15&-&-
 \end{array}
\end{align}

At each vertex $v$, assign signs to the members of $S_v$ with a prescribed product. A vertex of degree $d$ gives $2^{d-1}$ assignments, as in the parity constraints of Cai, F\"urer, and Immerman~\cite{CFI1992} and their variants~\cite{Roberson2026}. The $6\cdot4=24$ local assignments for $P$ also index the vertices of the magic square graphs of Atserias et~al.~\cite{AtseriasEtAl2019} (see also~\cite{RobersonSchmidt2022}). Taking all eleven stars separately would give $6\cdot4+5\cdot8=64$ parts.

At $p_1$ the eight assignments with product $1$ are $(a,b,c,abc)$, where $a,b,c\in\{-1,1\}$. Since $A_6=A_5A_3$, we give index $6$ the sign $ab$. Now the signs on $5,3,6$ are $(a,b,ab)$, and each of the four assignments at $r_2$ with product $1$ occurs twice, once for each choice of $c$ (see \cref{fig:assignments}). Thus we can omit the group at $r_2$. The same argument applies to $p_2,p_3,p_4$, since the extra operator in each row is the product of the first two. We can therefore omit $c_2,c_1,r_1$ as well.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line width=.65pt]
  \node[anchor=east] at (-1.58,.12) {$p_1$};
  \node[anchor=east,font=\footnotesize] at (-1.58,-.25) {$(5,3,1,7)$};
  \node[anchor=east] at (-1.58,-1.22) {$r_2$};
  \node[anchor=east,font=\footnotesize] at (-1.58,-1.59) {$(5,3,6)$};
  \foreach \k/\a/\b/\ab in {0/-/-/+,1/-/+/{-},2/+/-/{-},3/+/+/+}{
    \begin{scope}[xshift={\k*3.22cm}]
      \foreach \u/\c in {-.75/{-},.75/{+}}{
        \ifnum\k=0\let\dlast\c\else
          \ifnum\k=3\let\dlast\c\else
            \ifdim\u pt<0pt\def\dlast{+}\else\def\dlast{-}\fi
          \fi
        \fi
        \node[draw=black!44,rounded corners=1.3pt,minimum height=.53cm,inner sep=2.4pt] at (\u,0)
            {$\textstyle{\a}\,{\b}\,{\c}\,{\dlast}$};
        \draw[accent] (\u,-.27)--(0,-.95);
      }
      \draw[accent] (0,-.95)--(0,-1.13);
      \node[text=accent,draw=accent,fill=accent!4,rounded corners=1.3pt,minimum height=.53cm,inner sep=3pt] at (0,-1.4)
         {$\boldsymbol{{\a}\,{\b}\,{\ab}}$};
    \end{scope}
  }
\end{tikzpicture}
\caption{The map $(a,b,c,abc)\mapsto(a,b,ab)$ from the assignments at $p_1$ to those at $r_2$. The two assignments above each triple differ only in the last two signs.}
\label{fig:assignments}
\end{figure}

\begin{samepage}
\paragraph{The graphons.}
For each $\eps\in\{+1,-1\}$ we use the following seven groups of sign assignments,
\begin{align}\label{eq:groups}
 r_3,\quad c_3,\quad p_1,\quad p_2,\quad p_3,\quad p_4,\quad p_5.
\end{align}
\nopagebreak
At $v$ take all assignments to $S_v$ with product $\eps$ for $v\in\{c_3,p_5\}$ and $1$ otherwise. Set each extra sign equal to the product of the first two signs in its row and all absent coordinates to zero.
\end{samepage}

This gives $2\cdot4+5\cdot8=48$ points in $\{0,\pm1\}^{15}$. Give them equal mass and let $s_j^\eps$ denote the $j$th coordinate function. By~\eqref{eq:indices}, $\alpha_j\coloneqq\E[(s_j^\eps)^2]$ is independent of $\eps$ and
\begin{align*}
 48\alpha_j=
 \begin{cases}
 8 &\text{if }j=10,\\
 12 &\text{if }j\in\{6,8,12,14\},\\
 16 &\text{otherwise}.
 \end{cases}
\end{align*}
We use colors $0,1,\ldots,15$, reserving $0$ for the constant eigenfunction. Put $f_0^\eps\coloneqq1$ and $f_j^\eps\coloneqq s_j^\eps/\sqrt{\alpha_j}$ for $j\in[15]$. Within each group the coordinates present are distinct nonconstant squarefree monomials in independent uniform signs, up to fixed signs. For instance, in each extended row they are $a,b,c,abc,ab$. Consequently $f_0^\eps,\ldots,f_{15}^\eps$ are orthonormal.

Identify the $48$ points with equal intervals of $[0,1]$. We choose distinct positive rational eigenvalues for the nonconstant eigenfunctions, small enough to keep the kernel values in $[3/8,5/8]$. For definiteness, take $\lambda_0=1/2$ and $\lambda_j=j/8192$ for $j\in[15]$, and define
\begin{align}\label{eq:kernel}
 W_\eps(x,y)\coloneqq\frac12+\sum_{j=1}^{15}\frac{j}{8192} f_j^\eps(x) f_j^\eps(y),
 \qquad U\coloneqq W_{+1},\qquad W\coloneqq W_{-1}.
\end{align}
For $j\in[15]$ the products $f_j^\eps(x)f_j^\eps(y)$ belong to $\{0,\pm1/\alpha_j\}$, so all entries are rational and differ from $1/2$ by at most $6(1+\cdots+15)/8192<1/8$. The eigenvalues on the displayed orthonormal system are $1/2$ and $j/8192$ for $j\in[15]$, and the operator vanishes on its orthogonal complement. Hence both graphons are positive semidefinite of rank $16$ with simple nonzero spectrum and are regular of degree $1/2$. We describe their block structure in \cref{sec:matrices}.

\paragraph{The moment identities.}
Put $A_0\coloneqq\Id$. To apply \cref{prop:criterion} we need the operator identity for every word, including words with repeated letters. We also need nonnegativity to prevent cancellation when we compare the two densities on a nonplanar graph.

\begin{lemma}\label{lem:moments}
For every word $w=i_1\cdots i_k$ on $\{0,\ldots,15\}$ we have
\begin{align*}
 M_U(w)\ge0
 \qquad\text{and}\qquad
 M_U(w)A_{i_1}\cdots A_{i_k}=M_W(w)\Id.
\end{align*}
Moreover, $M_U(S_v)>0$ and $M_W(S_v)=\eta_v M_U(S_v)$ for every vertex $v$ of $P$ or $Q$.
\end{lemma}

\begin{proof}
Let $m_j(w)$ be the multiplicity of $j$ in $w$. Then
\begin{align*}
 M_{W_\eps}(w)=\bigg(\prod_{j=1}^{15}\alpha_j^{-m_j(w)/2}\bigg)
 \E\bigg[\prod_{\substack{j\in w\\j\ne0}}s_j^\eps\bigg].
\end{align*}
The first factor is positive and independent of $\eps$. Condition on a group $v$ in~\eqref{eq:groups}. If a nonzero color in $w$ is absent from this group, the conditional expectation vanishes. Otherwise, delete all occurrences of $0$, replace each occurrence of the extra index by the first two indices of its row, and cancel pairs of equal indices. For instance, at $p_1$ we may replace $6$ by $5,3$ since $s_6^\eps=s_5^\eps s_3^\eps$ and $A_6=A_5A_3$. These operations preserve both the sign product and the operator product, since the operators in a group commute.

If the remaining set is a proper nonempty subset of $S_v$, flipping one sign inside and one outside preserves the prescribed product and negates the sign product. Its conditional expectation is therefore zero. In the other two cases the expectation for $U$ is $1$, and for $W$ we have
\begin{align*}
 \begin{array}{c|cc}
 \text{remaining set}&\text{expectation for }W&\text{operator product}\\ \hline
 \varnothing&1&\Id\\
 S_v&\eta_v&\eta_v\Id
 \end{array}
\end{align*}
Thus, in each group the conditional expectation for $U$ is nonnegative. Multiplying it by $A_{i_1}\cdots A_{i_k}$ gives the conditional expectation for $W$ times $\Id$, also when both expectations vanish. Averaging over the seven groups and restoring the common positive factor proves the first assertion.

For each of the seven retained vertices $v$, the group at $v$ contributes positively to $M_U(S_v)$. For an omitted vertex we use its row in~\eqref{eq:indices}. For example, at $p_1$ the three signs on the star of $r_2$ satisfy
\begin{align*}
 s_5^\eps s_3^\eps s_6^\eps=(s_5^\eps s_3^\eps)^2=1.
\end{align*}
The same argument applies to $c_2,c_1,r_1$. Thus $M_U(S_v)>0$ for all eleven vertices. The operator product on the star of $v$ is $\eta_v\Id$ by~\eqref{eq:labels}, giving $M_W(S_v)=\eta_v M_U(S_v)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
The lower bounds follow from \cref{prop:rank,prop:steps}. For the graphons in~\eqref{eq:kernel}, \cref{lem:moments} and the reverse implication of \cref{prop:criterion} give $U\pl W$.

For a graph $F$, let $\mathcal C^-(F)$ consist of the colorings $c\colon E(F)\to\{0,\ldots,15\}$ with $m_U(F,c)>0$ and $\prod_{v\in V(F)}\sigma(S_c(v))=-1$. By \cref{lem:moments}, these are precisely the colorings for which $m_W(F,c)=-m_U(F,c)<0$. All other colorings contribute equally to the two densities. Thus~\eqref{eq:expand} gives
\begin{align}\label{eq:gap}
 t(F,U)-t(F,W)=2\sum_{c\in\mathcal C^-(F)}m_U(F,c)\prod_{e\in E(F)}\lambda_{c(e)}.
\end{align}
Every summand is positive. To finish the proof of~\eqref{eq:main}, it suffices to find one coloring in $\mathcal C^-(F)$ for each nonplanar graph $F$.

Suppose that $F$ is nonplanar. By Kuratowski's theorem~\cite{Kuratowski1930}, $F$ contains a subdivision of $P$ or $Q$. Following Arkhipov~\cite[Theorem~26]{Arkhipov2012}, define a coloring $c$ by giving each path the color of its original edge in~\eqref{eq:indices} and every other edge color $0$.

Since $f_0^\eps\equiv1$, edges of color $0$ do not affect any vertex moment. Subdividing an edge of color $i$ and keeping its color preserves the product of vertex moments, since $M_{W_\eps}(i,i)=1$. Thus only the branch vertices affect the sign. By \cref{lem:moments} their moments for $U$ are positive, and exactly one has $\eta_v=-1$. Hence $c\in\mathcal C^-(F)$, so~\eqref{eq:gap} gives $t(F,U)>t(F,W)$. Finally, the construction uses $48$ parts and \cref{prop:steps} gives $s(U)=s(W)=48$.
\end{proof}

\section{The two graphons in matrix form}\label{sec:matrices}
\Cref{fig:construction} shows how to obtain the two matrices in~\eqref{eq:kernel} from $P$ and $Q$. Order the groups as in~\eqref{eq:groups}. Within each group, number the assignments in lexicographic order of the free signs ($-1$ before $1$), reading across rows or down columns in~\eqref{eq:indices}. The first eight points belong to $r_3,c_3$ and the last forty to $p_1,\ldots,p_5$. Let $J_{48}$ be the $48\times48$ all-ones matrix. With respect to this partition, we have
\begin{align}\label{eq:decomp}
 U=\frac12 J_{48}+\begin{pmatrix}L_+&C\\ C^{\mathsf T}&R_+\end{pmatrix},
 \qquad
 W=\frac12 J_{48}+\begin{pmatrix}L_-&C\\ C^{\mathsf T}&R_-\end{pmatrix}.
\end{align}
The block $C$ is common to the two matrices. Its four terms come from the extra indices $6,8,12,14$ in~\eqref{eq:indices}. The four labels $3,4,5,11$ shared by the two cycles occur entirely among the last forty points and contribute only to $R_\eps$.

\paragraph{The two blowups.}
In the ordinary blowup $G[k]$, each vertex is replaced by $k$ independent vertices and each edge by a complete bipartite graph. Before sharing, the assignments give the vertex sets of $P[4]$ and $Q[8]$, with one dot per assignment in \cref{fig:construction}(a). The double circles in (a) mark $c_3$ and $p_5$, the two vertices with $\eta_v=-1$ in \cref{fig:cycles}. We realize $r_2,c_2,c_1,r_1$ inside $p_1,p_2,p_3,p_4$, respectively, and retain $r_3,c_3$ from $P[4]$.

\begin{samepage}
For an edge $uv$ of index $j$, the sign of the edge joining assignments $x$ at $u$ and $y$ at $v$ is the product of their signs at $j$. The dark bands in \cref{fig:construction}(a) expand to $K_{4,4}$ and $K_{8,8}$. In each case $j$ is the only common index, so~\eqref{eq:kernel} gives
\begin{align*}
 W_\eps(x,y)-\frac12
 =\frac{j}{8192\,\alpha_j}s_j^\eps(x)s_j^\eps(y)
 =\begin{cases}
   \displaystyle\eps\frac{15}{2048}(ab)(a'b') &\text{on }r_3\times c_3,\quad j=10,\\[8pt]
   \displaystyle\eps\frac{45}{8192}(abc)(a'b'c') &\text{on }p_4\times p_5,\quad j=15.
 \end{cases}
\end{align*}
\nopagebreak
The unprimed and primed letters are the free signs at $x$ and $y$, respectively. For instance, the signs at index $10$ are $ab$ at $r_3$ and $\eps a'b'$ at $c_3$. Thus the first row of the $r_3\times c_3$ block has signs $+,-,-,+$ in $U-\tfrac12 J_{48}$ and $-,+,+,-$ in $W-\tfrac12 J_{48}$. The numbers beside the vertices in (a) give the row and column indices within each block.
\end{samepage}

\paragraph{The common block.}
Restrict the column of signs $s_j^\eps$ to the first eight and last forty points, obtaining $a_j^\eps$ and $b_j^\eps$, respectively. By~\eqref{eq:indices}, both restrictions are nonzero precisely for $j\in\{6,8,12,14\}$. For these indices the signs are independent of $\eps$, so we drop the superscript. Since $\alpha_j=1/4$ for each such $j$, we obtain
\begin{align*}
 C=C_6+C_8+C_{12}+C_{14},
 \qquad C_j\coloneqq\frac{j}{2048}a_j b_j^{\mathsf T}.
\end{align*}
In \cref{fig:construction}(b), $(p_i,v)$ means that the eight assignments at $p_i$ also realize the four at $v$. For instance, index $6$ labels $r_2c_3$ in $P$. The projection from $p_1$ to $r_2$ in \cref{fig:assignments} therefore puts $C_6$ on $c_3\times p_1$. The four rank-one terms have disjoint supports.
\begin{align*}
 \begin{array}{c|cccc}
 j&6&8&12&14\\ \hline
 \text{edge of }P&r_2c_3&r_3c_2&r_3c_1&r_1c_3\\
 \text{support of }C_j&c_3\times p_1&r_3\times p_2&r_3\times p_3&c_3\times p_4
 \end{array}
\end{align*}

For the two diagonal blocks in \cref{fig:construction}(c),~\eqref{eq:kernel} gives
\begin{align*}
 L_\eps=\sum_{j=1}^{15}\frac{j}{8192\,\alpha_j}a_j^\eps(a_j^\eps)^{\mathsf T},
 \qquad
 R_\eps=\sum_{j=1}^{15}\frac{j}{8192\,\alpha_j}b_j^\eps(b_j^\eps)^{\mathsf T}.
\end{align*}
The first eight points carry the five indices $6,8,10,12,14$. The last forty carry all indices except $10$. Since the nonzero restrictions on each side are pairwise orthogonal, $L_\eps$, $R_\eps$ and $C$ have ranks $5$, $14$ and $4$, respectively. The four indices counted on both sides each give a single eigenfunction. Thus the rank can also be read from~\eqref{eq:decomp} as $1+5+14-4=16$.

\paragraph{The difference.}
Passing from $U$ to $W$ reverses the last sign at $c_3$ and at $p_5$ in the order of~\eqref{eq:indices}. At $c_3$ this sign has index $10$ and occurs elsewhere only at $r_3$. On the diagonal block at $c_3$ both factors in its term change sign, leaving the product unchanged. The same holds at $p_5$ for index $15$, which occurs elsewhere only at $p_4$. Thus in \cref{fig:construction}(d) the common block $C$ cancels, and only the two blocks from \cref{fig:construction}(a) and their transposes remain. Each entry of $U-W$ there is twice the corresponding entry of $U-\tfrac12 J_{48}$. In particular, $U$ and $W$ differ on precisely $2(4^2+8^2)=160$ of the $48^2$ rectangles.

\newcommand{\StorePanel}[2]{\expandafter\def\csname PlanarityPanel#1\endcsname{#2}}
\newcommand{\DrawPanel}[1]{\csname PlanarityPanel#1\endcsname}
\StorePanel{cross-6}{%
\definecolor{cellshade}{RGB}{252,219,191}
\pgfsetfillcolor{cellshade}
\rectrun{0}{-4}{2}\rectrun{6}{-4}{2}\rectrun{2}{-5}{4}\rectrun{0}{-6}{2}\rectrun{6}{-6}{2}\rectrun{2}{-7}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{178,186,200}
\pgfsetfillcolor{cellshade}
\rectrun{2}{-4}{4}\rectrun{0}{-5}{2}\rectrun{6}{-5}{2}\rectrun{2}{-6}{4}\rectrun{0}{-7}{2}\rectrun{6}{-7}{2}
\pgfusepath{fill}%
}
\StorePanel{cross-8}{%
\definecolor{cellshade}{RGB}{251,214,181}
\pgfsetfillcolor{cellshade}
\rectrun{8}{0}{2}\rectrun{14}{0}{2}\rectrun{10}{-1}{4}\rectrun{8}{-2}{2}\rectrun{14}{-2}{2}\rectrun{10}{-3}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{166,176,192}
\pgfsetfillcolor{cellshade}
\rectrun{10}{0}{4}\rectrun{8}{-1}{2}\rectrun{14}{-1}{2}\rectrun{10}{-2}{4}\rectrun{8}{-3}{2}\rectrun{14}{-3}{2}
\pgfusepath{fill}%
}
\StorePanel{cross-12}{%
\definecolor{cellshade}{RGB}{251,205,165}
\pgfsetfillcolor{cellshade}
\rectrun{16}{0}{2}\rectrun{22}{0}{2}\rectrun{16}{-1}{2}\rectrun{22}{-1}{2}\rectrun{18}{-2}{4}\rectrun{18}{-3}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{146,158,177}
\pgfsetfillcolor{cellshade}
\rectrun{18}{0}{4}\rectrun{18}{-1}{4}\rectrun{16}{-2}{2}\rectrun{22}{-2}{2}\rectrun{16}{-3}{2}\rectrun{22}{-3}{2}
\pgfusepath{fill}%
}
\StorePanel{cross-14}{%
\definecolor{cellshade}{RGB}{250,201,157}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-4}{2}\rectrun{30}{-4}{2}\rectrun{24}{-5}{2}\rectrun{30}{-5}{2}\rectrun{26}{-6}{4}\rectrun{26}{-7}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{138,150,171}
\pgfsetfillcolor{cellshade}
\rectrun{26}{-4}{4}\rectrun{26}{-5}{4}\rectrun{24}{-6}{2}\rectrun{30}{-6}{2}\rectrun{24}{-7}{2}\rectrun{30}{-7}{2}
\pgfusepath{fill}%
}
\StorePanel{cross}{%
\definecolor{cellshade}{RGB}{250,201,157}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-4}{2}\rectrun{30}{-4}{2}\rectrun{24}{-5}{2}\rectrun{30}{-5}{2}\rectrun{26}{-6}{4}\rectrun{26}{-7}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,205,165}
\pgfsetfillcolor{cellshade}
\rectrun{16}{0}{2}\rectrun{22}{0}{2}\rectrun{16}{-1}{2}\rectrun{22}{-1}{2}\rectrun{18}{-2}{4}\rectrun{18}{-3}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,214,181}
\pgfsetfillcolor{cellshade}
\rectrun{8}{0}{2}\rectrun{14}{0}{2}\rectrun{10}{-1}{4}\rectrun{8}{-2}{2}\rectrun{14}{-2}{2}\rectrun{10}{-3}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,219,191}
\pgfsetfillcolor{cellshade}
\rectrun{0}{-4}{2}\rectrun{6}{-4}{2}\rectrun{2}{-5}{4}\rectrun{0}{-6}{2}\rectrun{6}{-6}{2}\rectrun{2}{-7}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{178,186,200}
\pgfsetfillcolor{cellshade}
\rectrun{2}{-4}{4}\rectrun{0}{-5}{2}\rectrun{6}{-5}{2}\rectrun{2}{-6}{4}\rectrun{0}{-7}{2}\rectrun{6}{-7}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{166,176,192}
\pgfsetfillcolor{cellshade}
\rectrun{10}{0}{4}\rectrun{8}{-1}{2}\rectrun{14}{-1}{2}\rectrun{10}{-2}{4}\rectrun{8}{-3}{2}\rectrun{14}{-3}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{146,158,177}
\pgfsetfillcolor{cellshade}
\rectrun{18}{0}{4}\rectrun{18}{-1}{4}\rectrun{16}{-2}{2}\rectrun{22}{-2}{2}\rectrun{16}{-3}{2}\rectrun{22}{-3}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{138,150,171}
\pgfsetfillcolor{cellshade}
\rectrun{26}{-4}{4}\rectrun{26}{-5}{4}\rectrun{24}{-6}{2}\rectrun{30}{-6}{2}\rectrun{24}{-7}{2}\rectrun{30}{-7}{2}
\pgfusepath{fill}%
}
\StorePanel{heat-U}{%
\definecolor{cellshade}{RGB}{248,172,105}
\pgfsetfillcolor{cellshade}
\rectrun{47}{-40}{1}\rectrun{46}{-41}{1}\rectrun{45}{-42}{1}\rectrun{44}{-43}{1}\rectrun{43}{-44}{1}\rectrun{42}{-45}{1}\rectrun{41}{-46}{1}
\rectrun{40}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{248,176,113}
\pgfsetfillcolor{cellshade}
\rectrun{36}{-32}{1}\rectrun{37}{-33}{1}\rectrun{38}{-34}{1}\rectrun{39}{-35}{1}\rectrun{32}{-36}{1}\rectrun{33}{-37}{1}\rectrun{34}{-38}{1}
\rectrun{35}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{249,181,121}
\pgfsetfillcolor{cellshade}
\rectrun{28}{-24}{1}\rectrun{29}{-25}{1}\rectrun{30}{-26}{1}\rectrun{31}{-27}{1}\rectrun{24}{-28}{1}\rectrun{25}{-29}{1}\rectrun{26}{-30}{1}
\rectrun{27}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{249,185,130}
\pgfsetfillcolor{cellshade}
\rectrun{6}{-4}{1}\rectrun{7}{-5}{1}\rectrun{4}{-6}{1}\rectrun{5}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,191,140}
\pgfsetfillcolor{cellshade}
\rectrun{34}{-32}{1}\rectrun{35}{-33}{1}\rectrun{32}{-34}{1}\rectrun{33}{-35}{1}\rectrun{38}{-36}{1}\rectrun{39}{-37}{1}\rectrun{36}{-38}{1}
\rectrun{37}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,192,141}
\pgfsetfillcolor{cellshade}
\rectrun{2}{0}{1}\rectrun{3}{-1}{1}\rectrun{0}{-2}{1}\rectrun{1}{-3}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,199,154}
\pgfsetfillcolor{cellshade}
\rectrun{5}{0}{2}\rectrun{4}{-1}{1}\rectrun{7}{-1}{1}\rectrun{4}{-2}{1}\rectrun{7}{-2}{1}\rectrun{5}{-3}{2}\rectrun{1}{-4}{2}\rectrun{0}{-5}{1}
\rectrun{3}{-5}{1}\rectrun{0}{-6}{1}\rectrun{3}{-6}{1}\rectrun{1}{-7}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,200,156}
\pgfsetfillcolor{cellshade}
\rectrun{26}{-24}{1}\rectrun{27}{-25}{1}\rectrun{24}{-26}{1}\rectrun{25}{-27}{1}\rectrun{30}{-28}{1}\rectrun{31}{-29}{1}\rectrun{28}{-30}{1}
\rectrun{29}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,201,157}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-4}{2}\rectrun{38}{-4}{2}\rectrun{32}{-5}{2}\rectrun{38}{-5}{2}\rectrun{34}{-6}{4}\rectrun{34}{-7}{4}\rectrun{20}{-16}{1}
\rectrun{21}{-17}{1}\rectrun{22}{-18}{1}\rectrun{23}{-19}{1}\rectrun{16}{-20}{1}\rectrun{17}{-21}{1}\rectrun{18}{-22}{1}\rectrun{19}{-23}{1}
\rectrun{4}{-32}{2}\rectrun{4}{-33}{2}\rectrun{6}{-34}{2}\rectrun{6}{-35}{2}\rectrun{6}{-36}{2}\rectrun{6}{-37}{2}\rectrun{4}{-38}{2}
\rectrun{4}{-39}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,204,163}
\pgfsetfillcolor{cellshade}
\rectrun{18}{-16}{1}\rectrun{19}{-17}{1}\rectrun{16}{-18}{1}\rectrun{17}{-19}{1}\rectrun{22}{-20}{1}\rectrun{23}{-21}{1}\rectrun{20}{-22}{1}
\rectrun{21}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,205,165}
\pgfsetfillcolor{cellshade}
\rectrun{24}{0}{2}\rectrun{30}{0}{2}\rectrun{24}{-1}{2}\rectrun{30}{-1}{2}\rectrun{26}{-2}{4}\rectrun{26}{-3}{4}\rectrun{12}{-8}{1}
\rectrun{13}{-9}{1}\rectrun{14}{-10}{1}\rectrun{15}{-11}{1}\rectrun{8}{-12}{1}\rectrun{9}{-13}{1}\rectrun{10}{-14}{1}\rectrun{11}{-15}{1}
\rectrun{0}{-24}{2}\rectrun{0}{-25}{2}\rectrun{2}{-26}{2}\rectrun{2}{-27}{2}\rectrun{2}{-28}{2}\rectrun{2}{-29}{2}\rectrun{0}{-30}{2}
\rectrun{0}{-31}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,206,167}
\pgfsetfillcolor{cellshade}
\rectrun{41}{-32}{2}\rectrun{44}{-32}{1}\rectrun{47}{-32}{1}\rectrun{40}{-33}{1}\rectrun{43}{-33}{1}\rectrun{45}{-33}{2}\rectrun{40}{-34}{1}
\rectrun{43}{-34}{1}\rectrun{45}{-34}{2}\rectrun{41}{-35}{2}\rectrun{44}{-35}{1}\rectrun{47}{-35}{1}\rectrun{40}{-36}{1}\rectrun{43}{-36}{1}
\rectrun{45}{-36}{2}\rectrun{41}{-37}{2}\rectrun{44}{-37}{1}\rectrun{47}{-37}{1}\rectrun{41}{-38}{2}\rectrun{44}{-38}{1}\rectrun{47}{-38}{1}
\rectrun{40}{-39}{1}\rectrun{43}{-39}{1}\rectrun{45}{-39}{2}\rectrun{33}{-40}{2}\rectrun{36}{-40}{1}\rectrun{39}{-40}{1}\rectrun{32}{-41}{1}
\rectrun{35}{-41}{1}\rectrun{37}{-41}{2}\rectrun{32}{-42}{1}\rectrun{35}{-42}{1}\rectrun{37}{-42}{2}\rectrun{33}{-43}{2}\rectrun{36}{-43}{1}
\rectrun{39}{-43}{1}\rectrun{32}{-44}{1}\rectrun{35}{-44}{1}\rectrun{37}{-44}{2}\rectrun{33}{-45}{2}\rectrun{36}{-45}{1}\rectrun{39}{-45}{1}
\rectrun{33}{-46}{2}\rectrun{36}{-46}{1}\rectrun{39}{-46}{1}\rectrun{32}{-47}{1}\rectrun{35}{-47}{1}\rectrun{37}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,207,168}
\pgfsetfillcolor{cellshade}
\rectrun{1}{0}{1}\rectrun{0}{-1}{1}\rectrun{3}{-2}{1}\rectrun{2}{-3}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,210,173}
\pgfsetfillcolor{cellshade}
\rectrun{29}{-24}{1}\rectrun{31}{-24}{1}\rectrun{41}{-24}{1}\rectrun{43}{-24}{1}\rectrun{45}{-24}{1}\rectrun{47}{-24}{1}\rectrun{28}{-25}{1}
\rectrun{30}{-25}{1}\rectrun{40}{-25}{1}\rectrun{42}{-25}{1}\rectrun{44}{-25}{1}\rectrun{46}{-25}{1}\rectrun{29}{-26}{1}\rectrun{31}{-26}{1}
\rectrun{40}{-26}{1}\rectrun{42}{-26}{1}\rectrun{44}{-26}{1}\rectrun{46}{-26}{1}\rectrun{28}{-27}{1}\rectrun{30}{-27}{1}\rectrun{41}{-27}{1}
\rectrun{43}{-27}{1}\rectrun{45}{-27}{1}\rectrun{47}{-27}{1}\rectrun{25}{-28}{1}\rectrun{27}{-28}{1}\rectrun{40}{-28}{1}\rectrun{42}{-28}{1}
\rectrun{44}{-28}{1}\rectrun{46}{-28}{1}\rectrun{24}{-29}{1}\rectrun{26}{-29}{1}\rectrun{41}{-29}{1}\rectrun{43}{-29}{1}\rectrun{45}{-29}{1}
\rectrun{47}{-29}{1}\rectrun{25}{-30}{1}\rectrun{27}{-30}{1}\rectrun{41}{-30}{1}\rectrun{43}{-30}{1}\rectrun{45}{-30}{1}\rectrun{47}{-30}{1}
\rectrun{24}{-31}{1}\rectrun{26}{-31}{1}\rectrun{40}{-31}{1}\rectrun{42}{-31}{1}\rectrun{44}{-31}{1}\rectrun{46}{-31}{1}\rectrun{25}{-40}{2}
\rectrun{28}{-40}{1}\rectrun{31}{-40}{1}\rectrun{24}{-41}{1}\rectrun{27}{-41}{1}\rectrun{29}{-41}{2}\rectrun{25}{-42}{2}\rectrun{28}{-42}{1}
\rectrun{31}{-42}{1}\rectrun{24}{-43}{1}\rectrun{27}{-43}{1}\rectrun{29}{-43}{2}\rectrun{25}{-44}{2}\rectrun{28}{-44}{1}\rectrun{31}{-44}{1}
\rectrun{24}{-45}{1}\rectrun{27}{-45}{1}\rectrun{29}{-45}{2}\rectrun{25}{-46}{2}\rectrun{28}{-46}{1}\rectrun{31}{-46}{1}\rectrun{24}{-47}{1}
\rectrun{27}{-47}{1}\rectrun{29}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,211,176}
\pgfsetfillcolor{cellshade}
\rectrun{39}{-32}{1}\rectrun{38}{-33}{1}\rectrun{37}{-34}{1}\rectrun{36}{-35}{1}\rectrun{35}{-36}{1}\rectrun{34}{-37}{1}\rectrun{33}{-38}{1}
\rectrun{32}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,212,177}
\pgfsetfillcolor{cellshade}
\rectrun{10}{-8}{1}\rectrun{11}{-9}{1}\rectrun{8}{-10}{1}\rectrun{9}{-11}{1}\rectrun{14}{-12}{1}\rectrun{15}{-13}{1}\rectrun{12}{-14}{1}
\rectrun{13}{-15}{1}\rectrun{41}{-40}{1}\rectrun{40}{-41}{1}\rectrun{43}{-42}{1}\rectrun{42}{-43}{1}\rectrun{45}{-44}{1}\rectrun{44}{-45}{1}
\rectrun{47}{-46}{1}\rectrun{46}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,212,178}
\pgfsetfillcolor{cellshade}
\rectrun{37}{-32}{1}\rectrun{36}{-33}{1}\rectrun{39}{-34}{1}\rectrun{38}{-35}{1}\rectrun{33}{-36}{1}\rectrun{32}{-37}{1}\rectrun{35}{-38}{1}
\rectrun{34}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,213,180}
\pgfsetfillcolor{cellshade}
\rectrun{36}{-24}{4}\rectrun{36}{-25}{4}\rectrun{36}{-26}{4}\rectrun{36}{-27}{4}\rectrun{32}{-28}{4}\rectrun{32}{-29}{4}\rectrun{32}{-30}{4}
\rectrun{32}{-31}{4}\rectrun{28}{-32}{4}\rectrun{28}{-33}{4}\rectrun{28}{-34}{4}\rectrun{28}{-35}{4}\rectrun{24}{-36}{4}\rectrun{24}{-37}{4}
\rectrun{24}{-38}{4}\rectrun{24}{-39}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,214,181}
\pgfsetfillcolor{cellshade}
\rectrun{16}{0}{2}\rectrun{22}{0}{2}\rectrun{18}{-1}{4}\rectrun{16}{-2}{2}\rectrun{22}{-2}{2}\rectrun{18}{-3}{4}\rectrun{0}{-16}{1}
\rectrun{2}{-16}{1}\rectrun{0}{-17}{1}\rectrun{2}{-17}{1}\rectrun{1}{-18}{1}\rectrun{3}{-18}{1}\rectrun{1}{-19}{1}\rectrun{3}{-19}{1}
\rectrun{1}{-20}{1}\rectrun{3}{-20}{1}\rectrun{1}{-21}{1}\rectrun{3}{-21}{1}\rectrun{0}{-22}{1}\rectrun{2}{-22}{1}\rectrun{0}{-23}{1}
\rectrun{2}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,217,186}
\pgfsetfillcolor{cellshade}
\rectrun{5}{-4}{1}\rectrun{4}{-5}{1}\rectrun{7}{-6}{1}\rectrun{6}{-7}{1}\rectrun{23}{-16}{1}\rectrun{22}{-17}{1}\rectrun{21}{-18}{1}
\rectrun{20}{-19}{1}\rectrun{19}{-20}{1}\rectrun{18}{-21}{1}\rectrun{17}{-22}{1}\rectrun{16}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,217,187}
\pgfsetfillcolor{cellshade}
\rectrun{42}{-16}{2}\rectrun{46}{-16}{2}\rectrun{40}{-17}{2}\rectrun{44}{-17}{2}\rectrun{40}{-18}{2}\rectrun{44}{-18}{2}\rectrun{42}{-19}{2}
\rectrun{46}{-19}{2}\rectrun{40}{-20}{2}\rectrun{44}{-20}{2}\rectrun{42}{-21}{2}\rectrun{46}{-21}{2}\rectrun{42}{-22}{2}\rectrun{46}{-22}{2}
\rectrun{40}{-23}{2}\rectrun{44}{-23}{2}\rectrun{17}{-40}{2}\rectrun{20}{-40}{1}\rectrun{23}{-40}{1}\rectrun{17}{-41}{2}\rectrun{20}{-41}{1}
\rectrun{23}{-41}{1}\rectrun{16}{-42}{1}\rectrun{19}{-42}{1}\rectrun{21}{-42}{2}\rectrun{16}{-43}{1}\rectrun{19}{-43}{1}\rectrun{21}{-43}{2}
\rectrun{17}{-44}{2}\rectrun{20}{-44}{1}\rectrun{23}{-44}{1}\rectrun{17}{-45}{2}\rectrun{20}{-45}{1}\rectrun{23}{-45}{1}\rectrun{16}{-46}{1}
\rectrun{19}{-46}{1}\rectrun{21}{-46}{2}\rectrun{16}{-47}{1}\rectrun{19}{-47}{1}\rectrun{21}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,219,191}
\pgfsetfillcolor{cellshade}
\rectrun{8}{-4}{2}\rectrun{14}{-4}{2}\rectrun{10}{-5}{4}\rectrun{8}{-6}{2}\rectrun{14}{-6}{2}\rectrun{10}{-7}{4}\rectrun{4}{-8}{1}
\rectrun{6}{-8}{1}\rectrun{15}{-8}{1}\rectrun{4}{-9}{1}\rectrun{6}{-9}{1}\rectrun{14}{-9}{1}\rectrun{5}{-10}{1}\rectrun{7}{-10}{1}
\rectrun{13}{-10}{1}\rectrun{5}{-11}{1}\rectrun{7}{-11}{1}\rectrun{12}{-11}{1}\rectrun{5}{-12}{1}\rectrun{7}{-12}{1}\rectrun{11}{-12}{1}
\rectrun{5}{-13}{1}\rectrun{7}{-13}{1}\rectrun{10}{-13}{1}\rectrun{4}{-14}{1}\rectrun{6}{-14}{1}\rectrun{9}{-14}{1}\rectrun{4}{-15}{1}
\rectrun{6}{-15}{1}\rectrun{8}{-15}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,222,195}
\pgfsetfillcolor{cellshade}
\rectrun{44}{-8}{4}\rectrun{40}{-9}{4}\rectrun{40}{-10}{4}\rectrun{44}{-11}{4}\rectrun{40}{-12}{4}\rectrun{44}{-13}{4}\rectrun{44}{-14}{4}
\rectrun{40}{-15}{4}\rectrun{9}{-40}{2}\rectrun{12}{-40}{1}\rectrun{15}{-40}{1}\rectrun{9}{-41}{2}\rectrun{12}{-41}{1}\rectrun{15}{-41}{1}
\rectrun{9}{-42}{2}\rectrun{12}{-42}{1}\rectrun{15}{-42}{1}\rectrun{9}{-43}{2}\rectrun{12}{-43}{1}\rectrun{15}{-43}{1}\rectrun{8}{-44}{1}
\rectrun{11}{-44}{1}\rectrun{13}{-44}{2}\rectrun{8}{-45}{1}\rectrun{11}{-45}{1}\rectrun{13}{-45}{2}\rectrun{8}{-46}{1}\rectrun{11}{-46}{1}
\rectrun{13}{-46}{2}\rectrun{8}{-47}{1}\rectrun{11}{-47}{1}\rectrun{13}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,223,197}
\pgfsetfillcolor{cellshade}
\rectrun{3}{0}{1}\rectrun{2}{-1}{1}\rectrun{1}{-2}{1}\rectrun{0}{-3}{1}\rectrun{7}{-4}{1}\rectrun{6}{-5}{1}\rectrun{5}{-6}{1}\rectrun{4}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,227,204}
\pgfsetfillcolor{cellshade}
\rectrun{20}{-8}{4}\rectrun{20}{-9}{4}\rectrun{20}{-10}{4}\rectrun{20}{-11}{4}\rectrun{16}{-12}{4}\rectrun{16}{-13}{4}\rectrun{16}{-14}{4}
\rectrun{16}{-15}{4}\rectrun{12}{-16}{4}\rectrun{12}{-17}{4}\rectrun{12}{-18}{4}\rectrun{12}{-19}{4}\rectrun{8}{-20}{4}\rectrun{8}{-21}{4}
\rectrun{8}{-22}{4}\rectrun{8}{-23}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,228,206}
\pgfsetfillcolor{cellshade}
\rectrun{21}{-16}{1}\rectrun{20}{-17}{1}\rectrun{23}{-18}{1}\rectrun{22}{-19}{1}\rectrun{17}{-20}{1}\rectrun{16}{-21}{1}\rectrun{19}{-22}{1}
\rectrun{18}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,230,210}
\pgfsetfillcolor{cellshade}
\rectrun{13}{-8}{1}\rectrun{12}{-9}{1}\rectrun{15}{-10}{1}\rectrun{14}{-11}{1}\rectrun{9}{-12}{1}\rectrun{8}{-13}{1}\rectrun{11}{-14}{1}
\rectrun{10}{-15}{1}\rectrun{34}{-16}{2}\rectrun{38}{-16}{2}\rectrun{34}{-17}{2}\rectrun{38}{-17}{2}\rectrun{32}{-18}{2}\rectrun{36}{-18}{2}
\rectrun{32}{-19}{2}\rectrun{36}{-19}{2}\rectrun{34}{-20}{2}\rectrun{38}{-20}{2}\rectrun{34}{-21}{2}\rectrun{38}{-21}{2}\rectrun{32}{-22}{2}
\rectrun{36}{-22}{2}\rectrun{32}{-23}{2}\rectrun{36}{-23}{2}\rectrun{18}{-32}{2}\rectrun{22}{-32}{2}\rectrun{18}{-33}{2}\rectrun{22}{-33}{2}
\rectrun{16}{-34}{2}\rectrun{20}{-34}{2}\rectrun{16}{-35}{2}\rectrun{20}{-35}{2}\rectrun{18}{-36}{2}\rectrun{22}{-36}{2}\rectrun{18}{-37}{2}
\rectrun{22}{-37}{2}\rectrun{16}{-38}{2}\rectrun{20}{-38}{2}\rectrun{16}{-39}{2}\rectrun{20}{-39}{2}\rectrun{42}{-40}{1}\rectrun{43}{-41}{1}
\rectrun{40}{-42}{1}\rectrun{41}{-43}{1}\rectrun{46}{-44}{1}\rectrun{47}{-45}{1}\rectrun{44}{-46}{1}\rectrun{45}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,233,216}
\pgfsetfillcolor{cellshade}
\rectrun{26}{-8}{2}\rectrun{30}{-8}{2}\rectrun{26}{-9}{2}\rectrun{30}{-9}{2}\rectrun{24}{-10}{2}\rectrun{28}{-10}{2}\rectrun{24}{-11}{2}
\rectrun{28}{-11}{2}\rectrun{26}{-12}{2}\rectrun{30}{-12}{2}\rectrun{26}{-13}{2}\rectrun{30}{-13}{2}\rectrun{24}{-14}{2}\rectrun{28}{-14}{2}
\rectrun{24}{-15}{2}\rectrun{28}{-15}{2}\rectrun{10}{-24}{2}\rectrun{14}{-24}{2}\rectrun{10}{-25}{2}\rectrun{14}{-25}{2}\rectrun{8}{-26}{2}
\rectrun{12}{-26}{2}\rectrun{8}{-27}{2}\rectrun{12}{-27}{2}\rectrun{10}{-28}{2}\rectrun{14}{-28}{2}\rectrun{10}{-29}{2}\rectrun{14}{-29}{2}
\rectrun{8}{-30}{2}\rectrun{12}{-30}{2}\rectrun{8}{-31}{2}\rectrun{12}{-31}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,234,218}
\pgfsetfillcolor{cellshade}
\rectrun{19}{-16}{1}\rectrun{18}{-17}{1}\rectrun{17}{-18}{1}\rectrun{16}{-19}{1}\rectrun{23}{-20}{1}\rectrun{22}{-21}{1}\rectrun{21}{-22}{1}
\rectrun{20}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,237,223}
\pgfsetfillcolor{cellshade}
\rectrun{25}{-16}{1}\rectrun{27}{-16}{1}\rectrun{29}{-16}{1}\rectrun{31}{-16}{1}\rectrun{24}{-17}{1}\rectrun{26}{-17}{1}\rectrun{28}{-17}{1}
\rectrun{30}{-17}{1}\rectrun{25}{-18}{1}\rectrun{27}{-18}{1}\rectrun{29}{-18}{1}\rectrun{31}{-18}{1}\rectrun{24}{-19}{1}\rectrun{26}{-19}{1}
\rectrun{28}{-19}{1}\rectrun{30}{-19}{1}\rectrun{25}{-20}{1}\rectrun{27}{-20}{1}\rectrun{29}{-20}{1}\rectrun{31}{-20}{1}\rectrun{24}{-21}{1}
\rectrun{26}{-21}{1}\rectrun{28}{-21}{1}\rectrun{30}{-21}{1}\rectrun{25}{-22}{1}\rectrun{27}{-22}{1}\rectrun{29}{-22}{1}\rectrun{31}{-22}{1}
\rectrun{24}{-23}{1}\rectrun{26}{-23}{1}\rectrun{28}{-23}{1}\rectrun{30}{-23}{1}\rectrun{17}{-24}{1}\rectrun{19}{-24}{1}\rectrun{21}{-24}{1}
\rectrun{23}{-24}{1}\rectrun{16}{-25}{1}\rectrun{18}{-25}{1}\rectrun{20}{-25}{1}\rectrun{22}{-25}{1}\rectrun{17}{-26}{1}\rectrun{19}{-26}{1}
\rectrun{21}{-26}{1}\rectrun{23}{-26}{1}\rectrun{16}{-27}{1}\rectrun{18}{-27}{1}\rectrun{20}{-27}{1}\rectrun{22}{-27}{1}\rectrun{17}{-28}{1}
\rectrun{19}{-28}{1}\rectrun{21}{-28}{1}\rectrun{23}{-28}{1}\rectrun{16}{-29}{1}\rectrun{18}{-29}{1}\rectrun{20}{-29}{1}\rectrun{22}{-29}{1}
\rectrun{17}{-30}{1}\rectrun{19}{-30}{1}\rectrun{21}{-30}{1}\rectrun{23}{-30}{1}\rectrun{16}{-31}{1}\rectrun{18}{-31}{1}\rectrun{20}{-31}{1}
\rectrun{22}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{254,242,232}
\pgfsetfillcolor{cellshade}
\rectrun{33}{-8}{1}\rectrun{35}{-8}{1}\rectrun{37}{-8}{1}\rectrun{39}{-8}{1}\rectrun{32}{-9}{1}\rectrun{34}{-9}{1}\rectrun{36}{-9}{1}
\rectrun{38}{-9}{1}\rectrun{33}{-10}{1}\rectrun{35}{-10}{1}\rectrun{37}{-10}{1}\rectrun{39}{-10}{1}\rectrun{32}{-11}{1}\rectrun{34}{-11}{1}
\rectrun{36}{-11}{1}\rectrun{38}{-11}{1}\rectrun{33}{-12}{1}\rectrun{35}{-12}{1}\rectrun{37}{-12}{1}\rectrun{39}{-12}{1}\rectrun{32}{-13}{1}
\rectrun{34}{-13}{1}\rectrun{36}{-13}{1}\rectrun{38}{-13}{1}\rectrun{33}{-14}{1}\rectrun{35}{-14}{1}\rectrun{37}{-14}{1}\rectrun{39}{-14}{1}
\rectrun{32}{-15}{1}\rectrun{34}{-15}{1}\rectrun{36}{-15}{1}\rectrun{38}{-15}{1}\rectrun{9}{-32}{1}\rectrun{11}{-32}{1}\rectrun{13}{-32}{1}
\rectrun{15}{-32}{1}\rectrun{8}{-33}{1}\rectrun{10}{-33}{1}\rectrun{12}{-33}{1}\rectrun{14}{-33}{1}\rectrun{9}{-34}{1}\rectrun{11}{-34}{1}
\rectrun{13}{-34}{1}\rectrun{15}{-34}{1}\rectrun{8}{-35}{1}\rectrun{10}{-35}{1}\rectrun{12}{-35}{1}\rectrun{14}{-35}{1}\rectrun{9}{-36}{1}
\rectrun{11}{-36}{1}\rectrun{13}{-36}{1}\rectrun{15}{-36}{1}\rectrun{8}{-37}{1}\rectrun{10}{-37}{1}\rectrun{12}{-37}{1}\rectrun{14}{-37}{1}
\rectrun{9}{-38}{1}\rectrun{11}{-38}{1}\rectrun{13}{-38}{1}\rectrun{15}{-38}{1}\rectrun{8}{-39}{1}\rectrun{10}{-39}{1}\rectrun{12}{-39}{1}
\rectrun{14}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{228,231,236}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-8}{1}\rectrun{34}{-8}{1}\rectrun{36}{-8}{1}\rectrun{38}{-8}{1}\rectrun{33}{-9}{1}\rectrun{35}{-9}{1}\rectrun{37}{-9}{1}
\rectrun{39}{-9}{1}\rectrun{32}{-10}{1}\rectrun{34}{-10}{1}\rectrun{36}{-10}{1}\rectrun{38}{-10}{1}\rectrun{33}{-11}{1}\rectrun{35}{-11}{1}
\rectrun{37}{-11}{1}\rectrun{39}{-11}{1}\rectrun{32}{-12}{1}\rectrun{34}{-12}{1}\rectrun{36}{-12}{1}\rectrun{38}{-12}{1}\rectrun{33}{-13}{1}
\rectrun{35}{-13}{1}\rectrun{37}{-13}{1}\rectrun{39}{-13}{1}\rectrun{32}{-14}{1}\rectrun{34}{-14}{1}\rectrun{36}{-14}{1}\rectrun{38}{-14}{1}
\rectrun{33}{-15}{1}\rectrun{35}{-15}{1}\rectrun{37}{-15}{1}\rectrun{39}{-15}{1}\rectrun{8}{-32}{1}\rectrun{10}{-32}{1}\rectrun{12}{-32}{1}
\rectrun{14}{-32}{1}\rectrun{9}{-33}{1}\rectrun{11}{-33}{1}\rectrun{13}{-33}{1}\rectrun{15}{-33}{1}\rectrun{8}{-34}{1}\rectrun{10}{-34}{1}
\rectrun{12}{-34}{1}\rectrun{14}{-34}{1}\rectrun{9}{-35}{1}\rectrun{11}{-35}{1}\rectrun{13}{-35}{1}\rectrun{15}{-35}{1}\rectrun{8}{-36}{1}
\rectrun{10}{-36}{1}\rectrun{12}{-36}{1}\rectrun{14}{-36}{1}\rectrun{9}{-37}{1}\rectrun{11}{-37}{1}\rectrun{13}{-37}{1}\rectrun{15}{-37}{1}
\rectrun{8}{-38}{1}\rectrun{10}{-38}{1}\rectrun{12}{-38}{1}\rectrun{14}{-38}{1}\rectrun{9}{-39}{1}\rectrun{11}{-39}{1}\rectrun{13}{-39}{1}
\rectrun{15}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{217,221,228}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-16}{1}\rectrun{26}{-16}{1}\rectrun{28}{-16}{1}\rectrun{30}{-16}{1}\rectrun{25}{-17}{1}\rectrun{27}{-17}{1}\rectrun{29}{-17}{1}
\rectrun{31}{-17}{1}\rectrun{24}{-18}{1}\rectrun{26}{-18}{1}\rectrun{28}{-18}{1}\rectrun{30}{-18}{1}\rectrun{25}{-19}{1}\rectrun{27}{-19}{1}
\rectrun{29}{-19}{1}\rectrun{31}{-19}{1}\rectrun{24}{-20}{1}\rectrun{26}{-20}{1}\rectrun{28}{-20}{1}\rectrun{30}{-20}{1}\rectrun{25}{-21}{1}
\rectrun{27}{-21}{1}\rectrun{29}{-21}{1}\rectrun{31}{-21}{1}\rectrun{24}{-22}{1}\rectrun{26}{-22}{1}\rectrun{28}{-22}{1}\rectrun{30}{-22}{1}
\rectrun{25}{-23}{1}\rectrun{27}{-23}{1}\rectrun{29}{-23}{1}\rectrun{31}{-23}{1}\rectrun{16}{-24}{1}\rectrun{18}{-24}{1}\rectrun{20}{-24}{1}
\rectrun{22}{-24}{1}\rectrun{17}{-25}{1}\rectrun{19}{-25}{1}\rectrun{21}{-25}{1}\rectrun{23}{-25}{1}\rectrun{16}{-26}{1}\rectrun{18}{-26}{1}
\rectrun{20}{-26}{1}\rectrun{22}{-26}{1}\rectrun{17}{-27}{1}\rectrun{19}{-27}{1}\rectrun{21}{-27}{1}\rectrun{23}{-27}{1}\rectrun{16}{-28}{1}
\rectrun{18}{-28}{1}\rectrun{20}{-28}{1}\rectrun{22}{-28}{1}\rectrun{17}{-29}{1}\rectrun{19}{-29}{1}\rectrun{21}{-29}{1}\rectrun{23}{-29}{1}
\rectrun{16}{-30}{1}\rectrun{18}{-30}{1}\rectrun{20}{-30}{1}\rectrun{22}{-30}{1}\rectrun{17}{-31}{1}\rectrun{19}{-31}{1}\rectrun{21}{-31}{1}
\rectrun{23}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{213,218,225}
\pgfsetfillcolor{cellshade}
\rectrun{35}{-32}{1}\rectrun{34}{-33}{1}\rectrun{33}{-34}{1}\rectrun{32}{-35}{1}\rectrun{39}{-36}{1}\rectrun{38}{-37}{1}\rectrun{37}{-38}{1}
\rectrun{36}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{208,213,221}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-8}{2}\rectrun{28}{-8}{2}\rectrun{24}{-9}{2}\rectrun{28}{-9}{2}\rectrun{26}{-10}{2}\rectrun{30}{-10}{2}\rectrun{26}{-11}{2}
\rectrun{30}{-11}{2}\rectrun{24}{-12}{2}\rectrun{28}{-12}{2}\rectrun{24}{-13}{2}\rectrun{28}{-13}{2}\rectrun{26}{-14}{2}\rectrun{30}{-14}{2}
\rectrun{26}{-15}{2}\rectrun{30}{-15}{2}\rectrun{8}{-24}{2}\rectrun{12}{-24}{2}\rectrun{27}{-24}{1}\rectrun{8}{-25}{2}\rectrun{12}{-25}{2}
\rectrun{26}{-25}{1}\rectrun{10}{-26}{2}\rectrun{14}{-26}{2}\rectrun{25}{-26}{1}\rectrun{10}{-27}{2}\rectrun{14}{-27}{2}\rectrun{24}{-27}{1}
\rectrun{8}{-28}{2}\rectrun{12}{-28}{2}\rectrun{31}{-28}{1}\rectrun{8}{-29}{2}\rectrun{12}{-29}{2}\rectrun{30}{-29}{1}\rectrun{10}{-30}{2}
\rectrun{14}{-30}{2}\rectrun{29}{-30}{1}\rectrun{10}{-31}{2}\rectrun{14}{-31}{2}\rectrun{28}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{201,207,216}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-16}{2}\rectrun{36}{-16}{2}\rectrun{32}{-17}{2}\rectrun{36}{-17}{2}\rectrun{34}{-18}{2}\rectrun{38}{-18}{2}\rectrun{34}{-19}{2}
\rectrun{38}{-19}{2}\rectrun{32}{-20}{2}\rectrun{36}{-20}{2}\rectrun{32}{-21}{2}\rectrun{36}{-21}{2}\rectrun{34}{-22}{2}\rectrun{38}{-22}{2}
\rectrun{34}{-23}{2}\rectrun{38}{-23}{2}\rectrun{16}{-32}{2}\rectrun{20}{-32}{2}\rectrun{16}{-33}{2}\rectrun{20}{-33}{2}\rectrun{18}{-34}{2}
\rectrun{22}{-34}{2}\rectrun{18}{-35}{2}\rectrun{22}{-35}{2}\rectrun{16}{-36}{2}\rectrun{20}{-36}{2}\rectrun{16}{-37}{2}\rectrun{20}{-37}{2}
\rectrun{18}{-38}{2}\rectrun{22}{-38}{2}\rectrun{18}{-39}{2}\rectrun{22}{-39}{2}\rectrun{45}{-40}{1}\rectrun{44}{-41}{1}\rectrun{47}{-42}{1}
\rectrun{46}{-43}{1}\rectrun{41}{-44}{1}\rectrun{40}{-45}{1}\rectrun{43}{-46}{1}\rectrun{42}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{194,201,212}
\pgfsetfillcolor{cellshade}
\rectrun{16}{-8}{4}\rectrun{16}{-9}{4}\rectrun{16}{-10}{4}\rectrun{16}{-11}{4}\rectrun{20}{-12}{4}\rectrun{20}{-13}{4}\rectrun{20}{-14}{4}
\rectrun{20}{-15}{4}\rectrun{8}{-16}{4}\rectrun{8}{-17}{4}\rectrun{8}{-18}{4}\rectrun{8}{-19}{4}\rectrun{12}{-20}{4}\rectrun{12}{-21}{4}
\rectrun{12}{-22}{4}\rectrun{12}{-23}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{183,191,204}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-8}{4}\rectrun{44}{-9}{4}\rectrun{44}{-10}{4}\rectrun{40}{-11}{4}\rectrun{44}{-12}{4}\rectrun{40}{-13}{4}\rectrun{40}{-14}{4}
\rectrun{44}{-15}{4}\rectrun{8}{-40}{1}\rectrun{11}{-40}{1}\rectrun{13}{-40}{2}\rectrun{8}{-41}{1}\rectrun{11}{-41}{1}\rectrun{13}{-41}{2}
\rectrun{8}{-42}{1}\rectrun{11}{-42}{1}\rectrun{13}{-42}{2}\rectrun{8}{-43}{1}\rectrun{11}{-43}{1}\rectrun{13}{-43}{2}\rectrun{9}{-44}{2}
\rectrun{12}{-44}{1}\rectrun{15}{-44}{1}\rectrun{9}{-45}{2}\rectrun{12}{-45}{1}\rectrun{15}{-45}{1}\rectrun{9}{-46}{2}\rectrun{12}{-46}{1}
\rectrun{15}{-46}{1}\rectrun{9}{-47}{2}\rectrun{12}{-47}{1}\rectrun{15}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{178,186,200}
\pgfsetfillcolor{cellshade}
\rectrun{10}{-4}{4}\rectrun{8}{-5}{2}\rectrun{14}{-5}{2}\rectrun{10}{-6}{4}\rectrun{8}{-7}{2}\rectrun{14}{-7}{2}\rectrun{5}{-8}{1}
\rectrun{7}{-8}{1}\rectrun{9}{-8}{1}\rectrun{14}{-8}{1}\rectrun{5}{-9}{1}\rectrun{7}{-9}{2}\rectrun{15}{-9}{1}\rectrun{4}{-10}{1}
\rectrun{6}{-10}{1}\rectrun{11}{-10}{2}\rectrun{4}{-11}{1}\rectrun{6}{-11}{1}\rectrun{10}{-11}{1}\rectrun{13}{-11}{1}\rectrun{4}{-12}{1}
\rectrun{6}{-12}{1}\rectrun{10}{-12}{1}\rectrun{13}{-12}{1}\rectrun{4}{-13}{1}\rectrun{6}{-13}{1}\rectrun{11}{-13}{2}\rectrun{5}{-14}{1}
\rectrun{7}{-14}{2}\rectrun{15}{-14}{1}\rectrun{5}{-15}{1}\rectrun{7}{-15}{1}\rectrun{9}{-15}{1}\rectrun{14}{-15}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{175,184,198}
\pgfsetfillcolor{cellshade}
\rectrun{17}{-16}{1}\rectrun{16}{-17}{1}\rectrun{19}{-18}{1}\rectrun{18}{-19}{1}\rectrun{21}{-20}{1}\rectrun{20}{-21}{1}\rectrun{23}{-22}{1}
\rectrun{22}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{173,182,197}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-16}{2}\rectrun{44}{-16}{2}\rectrun{42}{-17}{2}\rectrun{46}{-17}{2}\rectrun{42}{-18}{2}\rectrun{46}{-18}{2}\rectrun{40}{-19}{2}
\rectrun{44}{-19}{2}\rectrun{42}{-20}{2}\rectrun{46}{-20}{2}\rectrun{40}{-21}{2}\rectrun{44}{-21}{2}\rectrun{40}{-22}{2}\rectrun{44}{-22}{2}
\rectrun{42}{-23}{2}\rectrun{46}{-23}{2}\rectrun{16}{-40}{1}\rectrun{19}{-40}{1}\rectrun{21}{-40}{2}\rectrun{16}{-41}{1}\rectrun{19}{-41}{1}
\rectrun{21}{-41}{2}\rectrun{17}{-42}{2}\rectrun{20}{-42}{1}\rectrun{23}{-42}{1}\rectrun{17}{-43}{2}\rectrun{20}{-43}{1}\rectrun{23}{-43}{1}
\rectrun{16}{-44}{1}\rectrun{19}{-44}{1}\rectrun{21}{-44}{2}\rectrun{16}{-45}{1}\rectrun{19}{-45}{1}\rectrun{21}{-45}{2}\rectrun{17}{-46}{2}
\rectrun{20}{-46}{1}\rectrun{23}{-46}{1}\rectrun{17}{-47}{2}\rectrun{20}{-47}{1}\rectrun{23}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{166,176,192}
\pgfsetfillcolor{cellshade}
\rectrun{18}{0}{4}\rectrun{16}{-1}{2}\rectrun{22}{-1}{2}\rectrun{18}{-2}{4}\rectrun{16}{-3}{2}\rectrun{22}{-3}{2}\rectrun{1}{-16}{1}
\rectrun{3}{-16}{1}\rectrun{1}{-17}{1}\rectrun{3}{-17}{1}\rectrun{0}{-18}{1}\rectrun{2}{-18}{1}\rectrun{0}{-19}{1}\rectrun{2}{-19}{1}
\rectrun{0}{-20}{1}\rectrun{2}{-20}{1}\rectrun{0}{-21}{1}\rectrun{2}{-21}{1}\rectrun{1}{-22}{1}\rectrun{3}{-22}{1}\rectrun{1}{-23}{1}
\rectrun{3}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{165,175,191}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-24}{4}\rectrun{32}{-25}{4}\rectrun{32}{-26}{4}\rectrun{32}{-27}{4}\rectrun{36}{-28}{4}\rectrun{36}{-29}{4}\rectrun{36}{-30}{4}
\rectrun{36}{-31}{4}\rectrun{24}{-32}{4}\rectrun{24}{-33}{4}\rectrun{24}{-34}{4}\rectrun{24}{-35}{4}\rectrun{28}{-36}{4}\rectrun{28}{-37}{4}
\rectrun{28}{-38}{4}\rectrun{28}{-39}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{161,171,188}
\pgfsetfillcolor{cellshade}
\rectrun{46}{-40}{1}\rectrun{47}{-41}{1}\rectrun{44}{-42}{1}\rectrun{45}{-43}{1}\rectrun{42}{-44}{1}\rectrun{43}{-45}{1}\rectrun{40}{-46}{1}
\rectrun{41}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{158,169,186}
\pgfsetfillcolor{cellshade}
\rectrun{22}{-16}{1}\rectrun{23}{-17}{1}\rectrun{20}{-18}{1}\rectrun{21}{-19}{1}\rectrun{18}{-20}{1}\rectrun{19}{-21}{1}\rectrun{16}{-22}{1}
\rectrun{17}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{157,168,185}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-24}{1}\rectrun{42}{-24}{1}\rectrun{44}{-24}{1}\rectrun{46}{-24}{1}\rectrun{41}{-25}{1}\rectrun{43}{-25}{1}\rectrun{45}{-25}{1}
\rectrun{47}{-25}{1}\rectrun{41}{-26}{1}\rectrun{43}{-26}{1}\rectrun{45}{-26}{1}\rectrun{47}{-26}{1}\rectrun{40}{-27}{1}\rectrun{42}{-27}{1}
\rectrun{44}{-27}{1}\rectrun{46}{-27}{1}\rectrun{41}{-28}{1}\rectrun{43}{-28}{1}\rectrun{45}{-28}{1}\rectrun{47}{-28}{1}\rectrun{40}{-29}{1}
\rectrun{42}{-29}{1}\rectrun{44}{-29}{1}\rectrun{46}{-29}{1}\rectrun{40}{-30}{1}\rectrun{42}{-30}{1}\rectrun{44}{-30}{1}\rectrun{46}{-30}{1}
\rectrun{41}{-31}{1}\rectrun{43}{-31}{1}\rectrun{45}{-31}{1}\rectrun{47}{-31}{1}\rectrun{24}{-40}{1}\rectrun{27}{-40}{1}\rectrun{29}{-40}{2}
\rectrun{25}{-41}{2}\rectrun{28}{-41}{1}\rectrun{31}{-41}{1}\rectrun{24}{-42}{1}\rectrun{27}{-42}{1}\rectrun{29}{-42}{2}\rectrun{25}{-43}{2}
\rectrun{28}{-43}{1}\rectrun{31}{-43}{1}\rectrun{24}{-44}{1}\rectrun{27}{-44}{1}\rectrun{29}{-44}{2}\rectrun{25}{-45}{2}\rectrun{28}{-45}{1}
\rectrun{31}{-45}{1}\rectrun{24}{-46}{1}\rectrun{27}{-46}{1}\rectrun{29}{-46}{2}\rectrun{25}{-47}{2}\rectrun{28}{-47}{1}\rectrun{31}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{150,161,180}
\pgfsetfillcolor{cellshade}
\rectrun{25}{-24}{1}\rectrun{24}{-25}{1}\rectrun{27}{-26}{1}\rectrun{26}{-27}{1}\rectrun{29}{-28}{1}\rectrun{28}{-29}{1}\rectrun{31}{-30}{1}
\rectrun{30}{-31}{1}\rectrun{40}{-32}{1}\rectrun{43}{-32}{1}\rectrun{45}{-32}{2}\rectrun{41}{-33}{2}\rectrun{44}{-33}{1}\rectrun{47}{-33}{1}
\rectrun{41}{-34}{2}\rectrun{44}{-34}{1}\rectrun{47}{-34}{1}\rectrun{40}{-35}{1}\rectrun{43}{-35}{1}\rectrun{45}{-35}{2}\rectrun{41}{-36}{2}
\rectrun{44}{-36}{1}\rectrun{47}{-36}{1}\rectrun{40}{-37}{1}\rectrun{43}{-37}{1}\rectrun{45}{-37}{2}\rectrun{40}{-38}{1}\rectrun{43}{-38}{1}
\rectrun{45}{-38}{2}\rectrun{41}{-39}{2}\rectrun{44}{-39}{1}\rectrun{47}{-39}{1}\rectrun{32}{-40}{1}\rectrun{35}{-40}{1}\rectrun{37}{-40}{2}
\rectrun{33}{-41}{2}\rectrun{36}{-41}{1}\rectrun{39}{-41}{1}\rectrun{33}{-42}{2}\rectrun{36}{-42}{1}\rectrun{39}{-42}{1}\rectrun{32}{-43}{1}
\rectrun{35}{-43}{1}\rectrun{37}{-43}{2}\rectrun{33}{-44}{2}\rectrun{36}{-44}{1}\rectrun{39}{-44}{1}\rectrun{32}{-45}{1}\rectrun{35}{-45}{1}
\rectrun{37}{-45}{2}\rectrun{32}{-46}{1}\rectrun{35}{-46}{1}\rectrun{37}{-46}{2}\rectrun{33}{-47}{2}\rectrun{36}{-47}{1}\rectrun{39}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{146,158,177}
\pgfsetfillcolor{cellshade}
\rectrun{26}{0}{4}\rectrun{26}{-1}{4}\rectrun{24}{-2}{2}\rectrun{30}{-2}{2}\rectrun{24}{-3}{2}\rectrun{30}{-3}{2}\rectrun{2}{-24}{2}
\rectrun{2}{-25}{2}\rectrun{0}{-26}{2}\rectrun{0}{-27}{2}\rectrun{0}{-28}{2}\rectrun{0}{-29}{2}\rectrun{2}{-30}{2}\rectrun{2}{-31}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{143,155,175}
\pgfsetfillcolor{cellshade}
\rectrun{30}{-24}{1}\rectrun{31}{-25}{1}\rectrun{28}{-26}{1}\rectrun{29}{-27}{1}\rectrun{26}{-28}{1}\rectrun{27}{-29}{1}\rectrun{24}{-30}{1}
\rectrun{25}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{141,153,174}
\pgfsetfillcolor{cellshade}
\rectrun{33}{-32}{1}\rectrun{32}{-33}{1}\rectrun{35}{-34}{1}\rectrun{34}{-35}{1}\rectrun{37}{-36}{1}\rectrun{36}{-37}{1}\rectrun{39}{-38}{1}
\rectrun{38}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{138,150,171}
\pgfsetfillcolor{cellshade}
\rectrun{34}{-4}{4}\rectrun{34}{-5}{4}\rectrun{32}{-6}{2}\rectrun{38}{-6}{2}\rectrun{32}{-7}{2}\rectrun{38}{-7}{2}\rectrun{6}{-32}{2}
\rectrun{6}{-33}{2}\rectrun{4}{-34}{2}\rectrun{4}{-35}{2}\rectrun{4}{-36}{2}\rectrun{4}{-37}{2}\rectrun{6}{-38}{2}\rectrun{6}{-39}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{135,147,169}
\pgfsetfillcolor{cellshade}
\rectrun{38}{-32}{1}\rectrun{39}{-33}{1}\rectrun{36}{-34}{1}\rectrun{37}{-35}{1}\rectrun{34}{-36}{1}\rectrun{35}{-37}{1}\rectrun{32}{-38}{1}
\rectrun{33}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{133,147,168}
\pgfsetfillcolor{cellshade}
\rectrun{4}{0}{1}\rectrun{7}{0}{1}\rectrun{5}{-1}{2}\rectrun{5}{-2}{2}\rectrun{4}{-3}{1}\rectrun{7}{-3}{1}\rectrun{0}{-4}{1}\rectrun{3}{-4}{1}
\rectrun{1}{-5}{2}\rectrun{1}{-6}{2}\rectrun{0}{-7}{1}\rectrun{3}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{122,136,160}
\pgfsetfillcolor{cellshade}
\rectrun{8}{-8}{1}\rectrun{9}{-9}{1}\rectrun{10}{-10}{1}\rectrun{11}{-11}{1}\rectrun{12}{-12}{1}\rectrun{13}{-13}{1}\rectrun{14}{-14}{1}
\rectrun{15}{-15}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{105,121,148}
\pgfsetfillcolor{cellshade}
\rectrun{16}{-16}{1}\rectrun{17}{-17}{1}\rectrun{18}{-18}{1}\rectrun{19}{-19}{1}\rectrun{20}{-20}{1}\rectrun{21}{-21}{1}\rectrun{22}{-22}{1}
\rectrun{23}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{75,94,126}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-40}{1}\rectrun{41}{-41}{1}\rectrun{42}{-42}{1}\rectrun{43}{-43}{1}\rectrun{44}{-44}{1}\rectrun{45}{-45}{1}\rectrun{46}{-46}{1}
\rectrun{47}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{73,92,125}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-24}{1}\rectrun{25}{-25}{1}\rectrun{26}{-26}{1}\rectrun{27}{-27}{1}\rectrun{28}{-28}{1}\rectrun{29}{-29}{1}\rectrun{30}{-30}{1}
\rectrun{31}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{69,89,123}
\pgfsetfillcolor{cellshade}
\rectrun{0}{0}{1}\rectrun{1}{-1}{1}\rectrun{2}{-2}{1}\rectrun{3}{-3}{1}\rectrun{4}{-4}{1}\rectrun{5}{-5}{1}\rectrun{6}{-6}{1}\rectrun{7}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{64,84,118}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-32}{1}\rectrun{33}{-33}{1}\rectrun{34}{-34}{1}\rectrun{35}{-35}{1}\rectrun{36}{-36}{1}\rectrun{37}{-37}{1}\rectrun{38}{-38}{1}
\rectrun{39}{-39}{1}
\pgfusepath{fill}%
}
\StorePanel{heat-W}{%
\definecolor{cellshade}{RGB}{248,172,105}
\pgfsetfillcolor{cellshade}
\rectrun{47}{-40}{1}\rectrun{46}{-41}{1}\rectrun{45}{-42}{1}\rectrun{44}{-43}{1}\rectrun{43}{-44}{1}\rectrun{42}{-45}{1}\rectrun{41}{-46}{1}
\rectrun{40}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{248,176,113}
\pgfsetfillcolor{cellshade}
\rectrun{36}{-32}{1}\rectrun{37}{-33}{1}\rectrun{38}{-34}{1}\rectrun{39}{-35}{1}\rectrun{32}{-36}{1}\rectrun{33}{-37}{1}\rectrun{34}{-38}{1}
\rectrun{35}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{249,181,121}
\pgfsetfillcolor{cellshade}
\rectrun{28}{-24}{1}\rectrun{29}{-25}{1}\rectrun{30}{-26}{1}\rectrun{31}{-27}{1}\rectrun{24}{-28}{1}\rectrun{25}{-29}{1}\rectrun{26}{-30}{1}
\rectrun{27}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{249,185,130}
\pgfsetfillcolor{cellshade}
\rectrun{6}{-4}{1}\rectrun{7}{-5}{1}\rectrun{4}{-6}{1}\rectrun{5}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,191,140}
\pgfsetfillcolor{cellshade}
\rectrun{34}{-32}{1}\rectrun{35}{-33}{1}\rectrun{32}{-34}{1}\rectrun{33}{-35}{1}\rectrun{38}{-36}{1}\rectrun{39}{-37}{1}\rectrun{36}{-38}{1}
\rectrun{37}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,192,141}
\pgfsetfillcolor{cellshade}
\rectrun{2}{0}{1}\rectrun{3}{-1}{1}\rectrun{0}{-2}{1}\rectrun{1}{-3}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,199,154}
\pgfsetfillcolor{cellshade}
\rectrun{4}{0}{1}\rectrun{7}{0}{1}\rectrun{5}{-1}{2}\rectrun{5}{-2}{2}\rectrun{4}{-3}{1}\rectrun{7}{-3}{1}\rectrun{0}{-4}{1}\rectrun{3}{-4}{1}
\rectrun{1}{-5}{2}\rectrun{1}{-6}{2}\rectrun{0}{-7}{1}\rectrun{3}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,200,156}
\pgfsetfillcolor{cellshade}
\rectrun{26}{-24}{1}\rectrun{27}{-25}{1}\rectrun{24}{-26}{1}\rectrun{25}{-27}{1}\rectrun{30}{-28}{1}\rectrun{31}{-29}{1}\rectrun{28}{-30}{1}
\rectrun{29}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{250,201,157}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-4}{2}\rectrun{38}{-4}{2}\rectrun{32}{-5}{2}\rectrun{38}{-5}{2}\rectrun{34}{-6}{4}\rectrun{34}{-7}{4}\rectrun{20}{-16}{1}
\rectrun{21}{-17}{1}\rectrun{22}{-18}{1}\rectrun{23}{-19}{1}\rectrun{16}{-20}{1}\rectrun{17}{-21}{1}\rectrun{18}{-22}{1}\rectrun{19}{-23}{1}
\rectrun{4}{-32}{2}\rectrun{4}{-33}{2}\rectrun{6}{-34}{2}\rectrun{6}{-35}{2}\rectrun{6}{-36}{2}\rectrun{6}{-37}{2}\rectrun{4}{-38}{2}
\rectrun{4}{-39}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,204,163}
\pgfsetfillcolor{cellshade}
\rectrun{18}{-16}{1}\rectrun{19}{-17}{1}\rectrun{16}{-18}{1}\rectrun{17}{-19}{1}\rectrun{22}{-20}{1}\rectrun{23}{-21}{1}\rectrun{20}{-22}{1}
\rectrun{21}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,205,165}
\pgfsetfillcolor{cellshade}
\rectrun{24}{0}{2}\rectrun{30}{0}{2}\rectrun{24}{-1}{2}\rectrun{30}{-1}{2}\rectrun{26}{-2}{4}\rectrun{26}{-3}{4}\rectrun{12}{-8}{1}
\rectrun{13}{-9}{1}\rectrun{14}{-10}{1}\rectrun{15}{-11}{1}\rectrun{8}{-12}{1}\rectrun{9}{-13}{1}\rectrun{10}{-14}{1}\rectrun{11}{-15}{1}
\rectrun{0}{-24}{2}\rectrun{0}{-25}{2}\rectrun{2}{-26}{2}\rectrun{2}{-27}{2}\rectrun{2}{-28}{2}\rectrun{2}{-29}{2}\rectrun{0}{-30}{2}
\rectrun{0}{-31}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,206,167}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-32}{1}\rectrun{43}{-32}{1}\rectrun{45}{-32}{2}\rectrun{41}{-33}{2}\rectrun{44}{-33}{1}\rectrun{47}{-33}{1}\rectrun{41}{-34}{2}
\rectrun{44}{-34}{1}\rectrun{47}{-34}{1}\rectrun{40}{-35}{1}\rectrun{43}{-35}{1}\rectrun{45}{-35}{2}\rectrun{41}{-36}{2}\rectrun{44}{-36}{1}
\rectrun{47}{-36}{1}\rectrun{40}{-37}{1}\rectrun{43}{-37}{1}\rectrun{45}{-37}{2}\rectrun{40}{-38}{1}\rectrun{43}{-38}{1}\rectrun{45}{-38}{2}
\rectrun{41}{-39}{2}\rectrun{44}{-39}{1}\rectrun{47}{-39}{1}\rectrun{32}{-40}{1}\rectrun{35}{-40}{1}\rectrun{37}{-40}{2}\rectrun{33}{-41}{2}
\rectrun{36}{-41}{1}\rectrun{39}{-41}{1}\rectrun{33}{-42}{2}\rectrun{36}{-42}{1}\rectrun{39}{-42}{1}\rectrun{32}{-43}{1}\rectrun{35}{-43}{1}
\rectrun{37}{-43}{2}\rectrun{33}{-44}{2}\rectrun{36}{-44}{1}\rectrun{39}{-44}{1}\rectrun{32}{-45}{1}\rectrun{35}{-45}{1}\rectrun{37}{-45}{2}
\rectrun{32}{-46}{1}\rectrun{35}{-46}{1}\rectrun{37}{-46}{2}\rectrun{33}{-47}{2}\rectrun{36}{-47}{1}\rectrun{39}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,207,168}
\pgfsetfillcolor{cellshade}
\rectrun{1}{0}{1}\rectrun{0}{-1}{1}\rectrun{3}{-2}{1}\rectrun{2}{-3}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,210,173}
\pgfsetfillcolor{cellshade}
\rectrun{29}{-24}{1}\rectrun{31}{-24}{1}\rectrun{41}{-24}{1}\rectrun{43}{-24}{1}\rectrun{45}{-24}{1}\rectrun{47}{-24}{1}\rectrun{28}{-25}{1}
\rectrun{30}{-25}{1}\rectrun{40}{-25}{1}\rectrun{42}{-25}{1}\rectrun{44}{-25}{1}\rectrun{46}{-25}{1}\rectrun{29}{-26}{1}\rectrun{31}{-26}{1}
\rectrun{40}{-26}{1}\rectrun{42}{-26}{1}\rectrun{44}{-26}{1}\rectrun{46}{-26}{1}\rectrun{28}{-27}{1}\rectrun{30}{-27}{1}\rectrun{41}{-27}{1}
\rectrun{43}{-27}{1}\rectrun{45}{-27}{1}\rectrun{47}{-27}{1}\rectrun{25}{-28}{1}\rectrun{27}{-28}{1}\rectrun{40}{-28}{1}\rectrun{42}{-28}{1}
\rectrun{44}{-28}{1}\rectrun{46}{-28}{1}\rectrun{24}{-29}{1}\rectrun{26}{-29}{1}\rectrun{41}{-29}{1}\rectrun{43}{-29}{1}\rectrun{45}{-29}{1}
\rectrun{47}{-29}{1}\rectrun{25}{-30}{1}\rectrun{27}{-30}{1}\rectrun{41}{-30}{1}\rectrun{43}{-30}{1}\rectrun{45}{-30}{1}\rectrun{47}{-30}{1}
\rectrun{24}{-31}{1}\rectrun{26}{-31}{1}\rectrun{40}{-31}{1}\rectrun{42}{-31}{1}\rectrun{44}{-31}{1}\rectrun{46}{-31}{1}\rectrun{25}{-40}{2}
\rectrun{28}{-40}{1}\rectrun{31}{-40}{1}\rectrun{24}{-41}{1}\rectrun{27}{-41}{1}\rectrun{29}{-41}{2}\rectrun{25}{-42}{2}\rectrun{28}{-42}{1}
\rectrun{31}{-42}{1}\rectrun{24}{-43}{1}\rectrun{27}{-43}{1}\rectrun{29}{-43}{2}\rectrun{25}{-44}{2}\rectrun{28}{-44}{1}\rectrun{31}{-44}{1}
\rectrun{24}{-45}{1}\rectrun{27}{-45}{1}\rectrun{29}{-45}{2}\rectrun{25}{-46}{2}\rectrun{28}{-46}{1}\rectrun{31}{-46}{1}\rectrun{24}{-47}{1}
\rectrun{27}{-47}{1}\rectrun{29}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,211,176}
\pgfsetfillcolor{cellshade}
\rectrun{39}{-32}{1}\rectrun{38}{-33}{1}\rectrun{37}{-34}{1}\rectrun{36}{-35}{1}\rectrun{35}{-36}{1}\rectrun{34}{-37}{1}\rectrun{33}{-38}{1}
\rectrun{32}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,212,177}
\pgfsetfillcolor{cellshade}
\rectrun{10}{-8}{1}\rectrun{11}{-9}{1}\rectrun{8}{-10}{1}\rectrun{9}{-11}{1}\rectrun{14}{-12}{1}\rectrun{15}{-13}{1}\rectrun{12}{-14}{1}
\rectrun{13}{-15}{1}\rectrun{41}{-40}{1}\rectrun{40}{-41}{1}\rectrun{43}{-42}{1}\rectrun{42}{-43}{1}\rectrun{45}{-44}{1}\rectrun{44}{-45}{1}
\rectrun{47}{-46}{1}\rectrun{46}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,212,178}
\pgfsetfillcolor{cellshade}
\rectrun{37}{-32}{1}\rectrun{36}{-33}{1}\rectrun{39}{-34}{1}\rectrun{38}{-35}{1}\rectrun{33}{-36}{1}\rectrun{32}{-37}{1}\rectrun{35}{-38}{1}
\rectrun{34}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,213,180}
\pgfsetfillcolor{cellshade}
\rectrun{36}{-24}{4}\rectrun{36}{-25}{4}\rectrun{36}{-26}{4}\rectrun{36}{-27}{4}\rectrun{32}{-28}{4}\rectrun{32}{-29}{4}\rectrun{32}{-30}{4}
\rectrun{32}{-31}{4}\rectrun{28}{-32}{4}\rectrun{28}{-33}{4}\rectrun{28}{-34}{4}\rectrun{28}{-35}{4}\rectrun{24}{-36}{4}\rectrun{24}{-37}{4}
\rectrun{24}{-38}{4}\rectrun{24}{-39}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{251,214,181}
\pgfsetfillcolor{cellshade}
\rectrun{16}{0}{2}\rectrun{22}{0}{2}\rectrun{18}{-1}{4}\rectrun{16}{-2}{2}\rectrun{22}{-2}{2}\rectrun{18}{-3}{4}\rectrun{0}{-16}{1}
\rectrun{2}{-16}{1}\rectrun{0}{-17}{1}\rectrun{2}{-17}{1}\rectrun{1}{-18}{1}\rectrun{3}{-18}{1}\rectrun{1}{-19}{1}\rectrun{3}{-19}{1}
\rectrun{1}{-20}{1}\rectrun{3}{-20}{1}\rectrun{1}{-21}{1}\rectrun{3}{-21}{1}\rectrun{0}{-22}{1}\rectrun{2}{-22}{1}\rectrun{0}{-23}{1}
\rectrun{2}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,217,186}
\pgfsetfillcolor{cellshade}
\rectrun{5}{-4}{1}\rectrun{4}{-5}{1}\rectrun{7}{-6}{1}\rectrun{6}{-7}{1}\rectrun{23}{-16}{1}\rectrun{22}{-17}{1}\rectrun{21}{-18}{1}
\rectrun{20}{-19}{1}\rectrun{19}{-20}{1}\rectrun{18}{-21}{1}\rectrun{17}{-22}{1}\rectrun{16}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,217,187}
\pgfsetfillcolor{cellshade}
\rectrun{42}{-16}{2}\rectrun{46}{-16}{2}\rectrun{40}{-17}{2}\rectrun{44}{-17}{2}\rectrun{40}{-18}{2}\rectrun{44}{-18}{2}\rectrun{42}{-19}{2}
\rectrun{46}{-19}{2}\rectrun{40}{-20}{2}\rectrun{44}{-20}{2}\rectrun{42}{-21}{2}\rectrun{46}{-21}{2}\rectrun{42}{-22}{2}\rectrun{46}{-22}{2}
\rectrun{40}{-23}{2}\rectrun{44}{-23}{2}\rectrun{17}{-40}{2}\rectrun{20}{-40}{1}\rectrun{23}{-40}{1}\rectrun{17}{-41}{2}\rectrun{20}{-41}{1}
\rectrun{23}{-41}{1}\rectrun{16}{-42}{1}\rectrun{19}{-42}{1}\rectrun{21}{-42}{2}\rectrun{16}{-43}{1}\rectrun{19}{-43}{1}\rectrun{21}{-43}{2}
\rectrun{17}{-44}{2}\rectrun{20}{-44}{1}\rectrun{23}{-44}{1}\rectrun{17}{-45}{2}\rectrun{20}{-45}{1}\rectrun{23}{-45}{1}\rectrun{16}{-46}{1}
\rectrun{19}{-46}{1}\rectrun{21}{-46}{2}\rectrun{16}{-47}{1}\rectrun{19}{-47}{1}\rectrun{21}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,219,191}
\pgfsetfillcolor{cellshade}
\rectrun{8}{-4}{2}\rectrun{14}{-4}{2}\rectrun{10}{-5}{4}\rectrun{8}{-6}{2}\rectrun{14}{-6}{2}\rectrun{10}{-7}{4}\rectrun{4}{-8}{1}
\rectrun{6}{-8}{1}\rectrun{15}{-8}{1}\rectrun{4}{-9}{1}\rectrun{6}{-9}{1}\rectrun{14}{-9}{1}\rectrun{5}{-10}{1}\rectrun{7}{-10}{1}
\rectrun{13}{-10}{1}\rectrun{5}{-11}{1}\rectrun{7}{-11}{1}\rectrun{12}{-11}{1}\rectrun{5}{-12}{1}\rectrun{7}{-12}{1}\rectrun{11}{-12}{1}
\rectrun{5}{-13}{1}\rectrun{7}{-13}{1}\rectrun{10}{-13}{1}\rectrun{4}{-14}{1}\rectrun{6}{-14}{1}\rectrun{9}{-14}{1}\rectrun{4}{-15}{1}
\rectrun{6}{-15}{1}\rectrun{8}{-15}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,222,195}
\pgfsetfillcolor{cellshade}
\rectrun{44}{-8}{4}\rectrun{40}{-9}{4}\rectrun{40}{-10}{4}\rectrun{44}{-11}{4}\rectrun{40}{-12}{4}\rectrun{44}{-13}{4}\rectrun{44}{-14}{4}
\rectrun{40}{-15}{4}\rectrun{9}{-40}{2}\rectrun{12}{-40}{1}\rectrun{15}{-40}{1}\rectrun{9}{-41}{2}\rectrun{12}{-41}{1}\rectrun{15}{-41}{1}
\rectrun{9}{-42}{2}\rectrun{12}{-42}{1}\rectrun{15}{-42}{1}\rectrun{9}{-43}{2}\rectrun{12}{-43}{1}\rectrun{15}{-43}{1}\rectrun{8}{-44}{1}
\rectrun{11}{-44}{1}\rectrun{13}{-44}{2}\rectrun{8}{-45}{1}\rectrun{11}{-45}{1}\rectrun{13}{-45}{2}\rectrun{8}{-46}{1}\rectrun{11}{-46}{1}
\rectrun{13}{-46}{2}\rectrun{8}{-47}{1}\rectrun{11}{-47}{1}\rectrun{13}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{252,223,197}
\pgfsetfillcolor{cellshade}
\rectrun{3}{0}{1}\rectrun{2}{-1}{1}\rectrun{1}{-2}{1}\rectrun{0}{-3}{1}\rectrun{7}{-4}{1}\rectrun{6}{-5}{1}\rectrun{5}{-6}{1}\rectrun{4}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,227,204}
\pgfsetfillcolor{cellshade}
\rectrun{20}{-8}{4}\rectrun{20}{-9}{4}\rectrun{20}{-10}{4}\rectrun{20}{-11}{4}\rectrun{16}{-12}{4}\rectrun{16}{-13}{4}\rectrun{16}{-14}{4}
\rectrun{16}{-15}{4}\rectrun{12}{-16}{4}\rectrun{12}{-17}{4}\rectrun{12}{-18}{4}\rectrun{12}{-19}{4}\rectrun{8}{-20}{4}\rectrun{8}{-21}{4}
\rectrun{8}{-22}{4}\rectrun{8}{-23}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,228,206}
\pgfsetfillcolor{cellshade}
\rectrun{21}{-16}{1}\rectrun{20}{-17}{1}\rectrun{23}{-18}{1}\rectrun{22}{-19}{1}\rectrun{17}{-20}{1}\rectrun{16}{-21}{1}\rectrun{19}{-22}{1}
\rectrun{18}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,230,210}
\pgfsetfillcolor{cellshade}
\rectrun{13}{-8}{1}\rectrun{12}{-9}{1}\rectrun{15}{-10}{1}\rectrun{14}{-11}{1}\rectrun{9}{-12}{1}\rectrun{8}{-13}{1}\rectrun{11}{-14}{1}
\rectrun{10}{-15}{1}\rectrun{34}{-16}{2}\rectrun{38}{-16}{2}\rectrun{34}{-17}{2}\rectrun{38}{-17}{2}\rectrun{32}{-18}{2}\rectrun{36}{-18}{2}
\rectrun{32}{-19}{2}\rectrun{36}{-19}{2}\rectrun{34}{-20}{2}\rectrun{38}{-20}{2}\rectrun{34}{-21}{2}\rectrun{38}{-21}{2}\rectrun{32}{-22}{2}
\rectrun{36}{-22}{2}\rectrun{32}{-23}{2}\rectrun{36}{-23}{2}\rectrun{18}{-32}{2}\rectrun{22}{-32}{2}\rectrun{18}{-33}{2}\rectrun{22}{-33}{2}
\rectrun{16}{-34}{2}\rectrun{20}{-34}{2}\rectrun{16}{-35}{2}\rectrun{20}{-35}{2}\rectrun{18}{-36}{2}\rectrun{22}{-36}{2}\rectrun{18}{-37}{2}
\rectrun{22}{-37}{2}\rectrun{16}{-38}{2}\rectrun{20}{-38}{2}\rectrun{16}{-39}{2}\rectrun{20}{-39}{2}\rectrun{42}{-40}{1}\rectrun{43}{-41}{1}
\rectrun{40}{-42}{1}\rectrun{41}{-43}{1}\rectrun{46}{-44}{1}\rectrun{47}{-45}{1}\rectrun{44}{-46}{1}\rectrun{45}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,233,216}
\pgfsetfillcolor{cellshade}
\rectrun{26}{-8}{2}\rectrun{30}{-8}{2}\rectrun{26}{-9}{2}\rectrun{30}{-9}{2}\rectrun{24}{-10}{2}\rectrun{28}{-10}{2}\rectrun{24}{-11}{2}
\rectrun{28}{-11}{2}\rectrun{26}{-12}{2}\rectrun{30}{-12}{2}\rectrun{26}{-13}{2}\rectrun{30}{-13}{2}\rectrun{24}{-14}{2}\rectrun{28}{-14}{2}
\rectrun{24}{-15}{2}\rectrun{28}{-15}{2}\rectrun{10}{-24}{2}\rectrun{14}{-24}{2}\rectrun{10}{-25}{2}\rectrun{14}{-25}{2}\rectrun{8}{-26}{2}
\rectrun{12}{-26}{2}\rectrun{8}{-27}{2}\rectrun{12}{-27}{2}\rectrun{10}{-28}{2}\rectrun{14}{-28}{2}\rectrun{10}{-29}{2}\rectrun{14}{-29}{2}
\rectrun{8}{-30}{2}\rectrun{12}{-30}{2}\rectrun{8}{-31}{2}\rectrun{12}{-31}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,234,218}
\pgfsetfillcolor{cellshade}
\rectrun{19}{-16}{1}\rectrun{18}{-17}{1}\rectrun{17}{-18}{1}\rectrun{16}{-19}{1}\rectrun{23}{-20}{1}\rectrun{22}{-21}{1}\rectrun{21}{-22}{1}
\rectrun{20}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{253,237,223}
\pgfsetfillcolor{cellshade}
\rectrun{25}{-16}{1}\rectrun{27}{-16}{1}\rectrun{29}{-16}{1}\rectrun{31}{-16}{1}\rectrun{24}{-17}{1}\rectrun{26}{-17}{1}\rectrun{28}{-17}{1}
\rectrun{30}{-17}{1}\rectrun{25}{-18}{1}\rectrun{27}{-18}{1}\rectrun{29}{-18}{1}\rectrun{31}{-18}{1}\rectrun{24}{-19}{1}\rectrun{26}{-19}{1}
\rectrun{28}{-19}{1}\rectrun{30}{-19}{1}\rectrun{25}{-20}{1}\rectrun{27}{-20}{1}\rectrun{29}{-20}{1}\rectrun{31}{-20}{1}\rectrun{24}{-21}{1}
\rectrun{26}{-21}{1}\rectrun{28}{-21}{1}\rectrun{30}{-21}{1}\rectrun{25}{-22}{1}\rectrun{27}{-22}{1}\rectrun{29}{-22}{1}\rectrun{31}{-22}{1}
\rectrun{24}{-23}{1}\rectrun{26}{-23}{1}\rectrun{28}{-23}{1}\rectrun{30}{-23}{1}\rectrun{17}{-24}{1}\rectrun{19}{-24}{1}\rectrun{21}{-24}{1}
\rectrun{23}{-24}{1}\rectrun{16}{-25}{1}\rectrun{18}{-25}{1}\rectrun{20}{-25}{1}\rectrun{22}{-25}{1}\rectrun{17}{-26}{1}\rectrun{19}{-26}{1}
\rectrun{21}{-26}{1}\rectrun{23}{-26}{1}\rectrun{16}{-27}{1}\rectrun{18}{-27}{1}\rectrun{20}{-27}{1}\rectrun{22}{-27}{1}\rectrun{17}{-28}{1}
\rectrun{19}{-28}{1}\rectrun{21}{-28}{1}\rectrun{23}{-28}{1}\rectrun{16}{-29}{1}\rectrun{18}{-29}{1}\rectrun{20}{-29}{1}\rectrun{22}{-29}{1}
\rectrun{17}{-30}{1}\rectrun{19}{-30}{1}\rectrun{21}{-30}{1}\rectrun{23}{-30}{1}\rectrun{16}{-31}{1}\rectrun{18}{-31}{1}\rectrun{20}{-31}{1}
\rectrun{22}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{254,242,232}
\pgfsetfillcolor{cellshade}
\rectrun{33}{-8}{1}\rectrun{35}{-8}{1}\rectrun{37}{-8}{1}\rectrun{39}{-8}{1}\rectrun{32}{-9}{1}\rectrun{34}{-9}{1}\rectrun{36}{-9}{1}
\rectrun{38}{-9}{1}\rectrun{33}{-10}{1}\rectrun{35}{-10}{1}\rectrun{37}{-10}{1}\rectrun{39}{-10}{1}\rectrun{32}{-11}{1}\rectrun{34}{-11}{1}
\rectrun{36}{-11}{1}\rectrun{38}{-11}{1}\rectrun{33}{-12}{1}\rectrun{35}{-12}{1}\rectrun{37}{-12}{1}\rectrun{39}{-12}{1}\rectrun{32}{-13}{1}
\rectrun{34}{-13}{1}\rectrun{36}{-13}{1}\rectrun{38}{-13}{1}\rectrun{33}{-14}{1}\rectrun{35}{-14}{1}\rectrun{37}{-14}{1}\rectrun{39}{-14}{1}
\rectrun{32}{-15}{1}\rectrun{34}{-15}{1}\rectrun{36}{-15}{1}\rectrun{38}{-15}{1}\rectrun{9}{-32}{1}\rectrun{11}{-32}{1}\rectrun{13}{-32}{1}
\rectrun{15}{-32}{1}\rectrun{8}{-33}{1}\rectrun{10}{-33}{1}\rectrun{12}{-33}{1}\rectrun{14}{-33}{1}\rectrun{9}{-34}{1}\rectrun{11}{-34}{1}
\rectrun{13}{-34}{1}\rectrun{15}{-34}{1}\rectrun{8}{-35}{1}\rectrun{10}{-35}{1}\rectrun{12}{-35}{1}\rectrun{14}{-35}{1}\rectrun{9}{-36}{1}
\rectrun{11}{-36}{1}\rectrun{13}{-36}{1}\rectrun{15}{-36}{1}\rectrun{8}{-37}{1}\rectrun{10}{-37}{1}\rectrun{12}{-37}{1}\rectrun{14}{-37}{1}
\rectrun{9}{-38}{1}\rectrun{11}{-38}{1}\rectrun{13}{-38}{1}\rectrun{15}{-38}{1}\rectrun{8}{-39}{1}\rectrun{10}{-39}{1}\rectrun{12}{-39}{1}
\rectrun{14}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{228,231,236}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-8}{1}\rectrun{34}{-8}{1}\rectrun{36}{-8}{1}\rectrun{38}{-8}{1}\rectrun{33}{-9}{1}\rectrun{35}{-9}{1}\rectrun{37}{-9}{1}
\rectrun{39}{-9}{1}\rectrun{32}{-10}{1}\rectrun{34}{-10}{1}\rectrun{36}{-10}{1}\rectrun{38}{-10}{1}\rectrun{33}{-11}{1}\rectrun{35}{-11}{1}
\rectrun{37}{-11}{1}\rectrun{39}{-11}{1}\rectrun{32}{-12}{1}\rectrun{34}{-12}{1}\rectrun{36}{-12}{1}\rectrun{38}{-12}{1}\rectrun{33}{-13}{1}
\rectrun{35}{-13}{1}\rectrun{37}{-13}{1}\rectrun{39}{-13}{1}\rectrun{32}{-14}{1}\rectrun{34}{-14}{1}\rectrun{36}{-14}{1}\rectrun{38}{-14}{1}
\rectrun{33}{-15}{1}\rectrun{35}{-15}{1}\rectrun{37}{-15}{1}\rectrun{39}{-15}{1}\rectrun{8}{-32}{1}\rectrun{10}{-32}{1}\rectrun{12}{-32}{1}
\rectrun{14}{-32}{1}\rectrun{9}{-33}{1}\rectrun{11}{-33}{1}\rectrun{13}{-33}{1}\rectrun{15}{-33}{1}\rectrun{8}{-34}{1}\rectrun{10}{-34}{1}
\rectrun{12}{-34}{1}\rectrun{14}{-34}{1}\rectrun{9}{-35}{1}\rectrun{11}{-35}{1}\rectrun{13}{-35}{1}\rectrun{15}{-35}{1}\rectrun{8}{-36}{1}
\rectrun{10}{-36}{1}\rectrun{12}{-36}{1}\rectrun{14}{-36}{1}\rectrun{9}{-37}{1}\rectrun{11}{-37}{1}\rectrun{13}{-37}{1}\rectrun{15}{-37}{1}
\rectrun{8}{-38}{1}\rectrun{10}{-38}{1}\rectrun{12}{-38}{1}\rectrun{14}{-38}{1}\rectrun{9}{-39}{1}\rectrun{11}{-39}{1}\rectrun{13}{-39}{1}
\rectrun{15}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{217,221,228}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-16}{1}\rectrun{26}{-16}{1}\rectrun{28}{-16}{1}\rectrun{30}{-16}{1}\rectrun{25}{-17}{1}\rectrun{27}{-17}{1}\rectrun{29}{-17}{1}
\rectrun{31}{-17}{1}\rectrun{24}{-18}{1}\rectrun{26}{-18}{1}\rectrun{28}{-18}{1}\rectrun{30}{-18}{1}\rectrun{25}{-19}{1}\rectrun{27}{-19}{1}
\rectrun{29}{-19}{1}\rectrun{31}{-19}{1}\rectrun{24}{-20}{1}\rectrun{26}{-20}{1}\rectrun{28}{-20}{1}\rectrun{30}{-20}{1}\rectrun{25}{-21}{1}
\rectrun{27}{-21}{1}\rectrun{29}{-21}{1}\rectrun{31}{-21}{1}\rectrun{24}{-22}{1}\rectrun{26}{-22}{1}\rectrun{28}{-22}{1}\rectrun{30}{-22}{1}
\rectrun{25}{-23}{1}\rectrun{27}{-23}{1}\rectrun{29}{-23}{1}\rectrun{31}{-23}{1}\rectrun{16}{-24}{1}\rectrun{18}{-24}{1}\rectrun{20}{-24}{1}
\rectrun{22}{-24}{1}\rectrun{17}{-25}{1}\rectrun{19}{-25}{1}\rectrun{21}{-25}{1}\rectrun{23}{-25}{1}\rectrun{16}{-26}{1}\rectrun{18}{-26}{1}
\rectrun{20}{-26}{1}\rectrun{22}{-26}{1}\rectrun{17}{-27}{1}\rectrun{19}{-27}{1}\rectrun{21}{-27}{1}\rectrun{23}{-27}{1}\rectrun{16}{-28}{1}
\rectrun{18}{-28}{1}\rectrun{20}{-28}{1}\rectrun{22}{-28}{1}\rectrun{17}{-29}{1}\rectrun{19}{-29}{1}\rectrun{21}{-29}{1}\rectrun{23}{-29}{1}
\rectrun{16}{-30}{1}\rectrun{18}{-30}{1}\rectrun{20}{-30}{1}\rectrun{22}{-30}{1}\rectrun{17}{-31}{1}\rectrun{19}{-31}{1}\rectrun{21}{-31}{1}
\rectrun{23}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{213,218,225}
\pgfsetfillcolor{cellshade}
\rectrun{35}{-32}{1}\rectrun{34}{-33}{1}\rectrun{33}{-34}{1}\rectrun{32}{-35}{1}\rectrun{39}{-36}{1}\rectrun{38}{-37}{1}\rectrun{37}{-38}{1}
\rectrun{36}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{208,213,221}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-8}{2}\rectrun{28}{-8}{2}\rectrun{24}{-9}{2}\rectrun{28}{-9}{2}\rectrun{26}{-10}{2}\rectrun{30}{-10}{2}\rectrun{26}{-11}{2}
\rectrun{30}{-11}{2}\rectrun{24}{-12}{2}\rectrun{28}{-12}{2}\rectrun{24}{-13}{2}\rectrun{28}{-13}{2}\rectrun{26}{-14}{2}\rectrun{30}{-14}{2}
\rectrun{26}{-15}{2}\rectrun{30}{-15}{2}\rectrun{8}{-24}{2}\rectrun{12}{-24}{2}\rectrun{27}{-24}{1}\rectrun{8}{-25}{2}\rectrun{12}{-25}{2}
\rectrun{26}{-25}{1}\rectrun{10}{-26}{2}\rectrun{14}{-26}{2}\rectrun{25}{-26}{1}\rectrun{10}{-27}{2}\rectrun{14}{-27}{2}\rectrun{24}{-27}{1}
\rectrun{8}{-28}{2}\rectrun{12}{-28}{2}\rectrun{31}{-28}{1}\rectrun{8}{-29}{2}\rectrun{12}{-29}{2}\rectrun{30}{-29}{1}\rectrun{10}{-30}{2}
\rectrun{14}{-30}{2}\rectrun{29}{-30}{1}\rectrun{10}{-31}{2}\rectrun{14}{-31}{2}\rectrun{28}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{201,207,216}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-16}{2}\rectrun{36}{-16}{2}\rectrun{32}{-17}{2}\rectrun{36}{-17}{2}\rectrun{34}{-18}{2}\rectrun{38}{-18}{2}\rectrun{34}{-19}{2}
\rectrun{38}{-19}{2}\rectrun{32}{-20}{2}\rectrun{36}{-20}{2}\rectrun{32}{-21}{2}\rectrun{36}{-21}{2}\rectrun{34}{-22}{2}\rectrun{38}{-22}{2}
\rectrun{34}{-23}{2}\rectrun{38}{-23}{2}\rectrun{16}{-32}{2}\rectrun{20}{-32}{2}\rectrun{16}{-33}{2}\rectrun{20}{-33}{2}\rectrun{18}{-34}{2}
\rectrun{22}{-34}{2}\rectrun{18}{-35}{2}\rectrun{22}{-35}{2}\rectrun{16}{-36}{2}\rectrun{20}{-36}{2}\rectrun{16}{-37}{2}\rectrun{20}{-37}{2}
\rectrun{18}{-38}{2}\rectrun{22}{-38}{2}\rectrun{18}{-39}{2}\rectrun{22}{-39}{2}\rectrun{45}{-40}{1}\rectrun{44}{-41}{1}\rectrun{47}{-42}{1}
\rectrun{46}{-43}{1}\rectrun{41}{-44}{1}\rectrun{40}{-45}{1}\rectrun{43}{-46}{1}\rectrun{42}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{194,201,212}
\pgfsetfillcolor{cellshade}
\rectrun{16}{-8}{4}\rectrun{16}{-9}{4}\rectrun{16}{-10}{4}\rectrun{16}{-11}{4}\rectrun{20}{-12}{4}\rectrun{20}{-13}{4}\rectrun{20}{-14}{4}
\rectrun{20}{-15}{4}\rectrun{8}{-16}{4}\rectrun{8}{-17}{4}\rectrun{8}{-18}{4}\rectrun{8}{-19}{4}\rectrun{12}{-20}{4}\rectrun{12}{-21}{4}
\rectrun{12}{-22}{4}\rectrun{12}{-23}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{183,191,204}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-8}{4}\rectrun{44}{-9}{4}\rectrun{44}{-10}{4}\rectrun{40}{-11}{4}\rectrun{44}{-12}{4}\rectrun{40}{-13}{4}\rectrun{40}{-14}{4}
\rectrun{44}{-15}{4}\rectrun{8}{-40}{1}\rectrun{11}{-40}{1}\rectrun{13}{-40}{2}\rectrun{8}{-41}{1}\rectrun{11}{-41}{1}\rectrun{13}{-41}{2}
\rectrun{8}{-42}{1}\rectrun{11}{-42}{1}\rectrun{13}{-42}{2}\rectrun{8}{-43}{1}\rectrun{11}{-43}{1}\rectrun{13}{-43}{2}\rectrun{9}{-44}{2}
\rectrun{12}{-44}{1}\rectrun{15}{-44}{1}\rectrun{9}{-45}{2}\rectrun{12}{-45}{1}\rectrun{15}{-45}{1}\rectrun{9}{-46}{2}\rectrun{12}{-46}{1}
\rectrun{15}{-46}{1}\rectrun{9}{-47}{2}\rectrun{12}{-47}{1}\rectrun{15}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{178,186,200}
\pgfsetfillcolor{cellshade}
\rectrun{10}{-4}{4}\rectrun{8}{-5}{2}\rectrun{14}{-5}{2}\rectrun{10}{-6}{4}\rectrun{8}{-7}{2}\rectrun{14}{-7}{2}\rectrun{5}{-8}{1}
\rectrun{7}{-8}{1}\rectrun{9}{-8}{1}\rectrun{14}{-8}{1}\rectrun{5}{-9}{1}\rectrun{7}{-9}{2}\rectrun{15}{-9}{1}\rectrun{4}{-10}{1}
\rectrun{6}{-10}{1}\rectrun{11}{-10}{2}\rectrun{4}{-11}{1}\rectrun{6}{-11}{1}\rectrun{10}{-11}{1}\rectrun{13}{-11}{1}\rectrun{4}{-12}{1}
\rectrun{6}{-12}{1}\rectrun{10}{-12}{1}\rectrun{13}{-12}{1}\rectrun{4}{-13}{1}\rectrun{6}{-13}{1}\rectrun{11}{-13}{2}\rectrun{5}{-14}{1}
\rectrun{7}{-14}{2}\rectrun{15}{-14}{1}\rectrun{5}{-15}{1}\rectrun{7}{-15}{1}\rectrun{9}{-15}{1}\rectrun{14}{-15}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{175,184,198}
\pgfsetfillcolor{cellshade}
\rectrun{17}{-16}{1}\rectrun{16}{-17}{1}\rectrun{19}{-18}{1}\rectrun{18}{-19}{1}\rectrun{21}{-20}{1}\rectrun{20}{-21}{1}\rectrun{23}{-22}{1}
\rectrun{22}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{173,182,197}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-16}{2}\rectrun{44}{-16}{2}\rectrun{42}{-17}{2}\rectrun{46}{-17}{2}\rectrun{42}{-18}{2}\rectrun{46}{-18}{2}\rectrun{40}{-19}{2}
\rectrun{44}{-19}{2}\rectrun{42}{-20}{2}\rectrun{46}{-20}{2}\rectrun{40}{-21}{2}\rectrun{44}{-21}{2}\rectrun{40}{-22}{2}\rectrun{44}{-22}{2}
\rectrun{42}{-23}{2}\rectrun{46}{-23}{2}\rectrun{16}{-40}{1}\rectrun{19}{-40}{1}\rectrun{21}{-40}{2}\rectrun{16}{-41}{1}\rectrun{19}{-41}{1}
\rectrun{21}{-41}{2}\rectrun{17}{-42}{2}\rectrun{20}{-42}{1}\rectrun{23}{-42}{1}\rectrun{17}{-43}{2}\rectrun{20}{-43}{1}\rectrun{23}{-43}{1}
\rectrun{16}{-44}{1}\rectrun{19}{-44}{1}\rectrun{21}{-44}{2}\rectrun{16}{-45}{1}\rectrun{19}{-45}{1}\rectrun{21}{-45}{2}\rectrun{17}{-46}{2}
\rectrun{20}{-46}{1}\rectrun{23}{-46}{1}\rectrun{17}{-47}{2}\rectrun{20}{-47}{1}\rectrun{23}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{166,176,192}
\pgfsetfillcolor{cellshade}
\rectrun{18}{0}{4}\rectrun{16}{-1}{2}\rectrun{22}{-1}{2}\rectrun{18}{-2}{4}\rectrun{16}{-3}{2}\rectrun{22}{-3}{2}\rectrun{1}{-16}{1}
\rectrun{3}{-16}{1}\rectrun{1}{-17}{1}\rectrun{3}{-17}{1}\rectrun{0}{-18}{1}\rectrun{2}{-18}{1}\rectrun{0}{-19}{1}\rectrun{2}{-19}{1}
\rectrun{0}{-20}{1}\rectrun{2}{-20}{1}\rectrun{0}{-21}{1}\rectrun{2}{-21}{1}\rectrun{1}{-22}{1}\rectrun{3}{-22}{1}\rectrun{1}{-23}{1}
\rectrun{3}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{165,175,191}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-24}{4}\rectrun{32}{-25}{4}\rectrun{32}{-26}{4}\rectrun{32}{-27}{4}\rectrun{36}{-28}{4}\rectrun{36}{-29}{4}\rectrun{36}{-30}{4}
\rectrun{36}{-31}{4}\rectrun{24}{-32}{4}\rectrun{24}{-33}{4}\rectrun{24}{-34}{4}\rectrun{24}{-35}{4}\rectrun{28}{-36}{4}\rectrun{28}{-37}{4}
\rectrun{28}{-38}{4}\rectrun{28}{-39}{4}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{161,171,188}
\pgfsetfillcolor{cellshade}
\rectrun{46}{-40}{1}\rectrun{47}{-41}{1}\rectrun{44}{-42}{1}\rectrun{45}{-43}{1}\rectrun{42}{-44}{1}\rectrun{43}{-45}{1}\rectrun{40}{-46}{1}
\rectrun{41}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{158,169,186}
\pgfsetfillcolor{cellshade}
\rectrun{22}{-16}{1}\rectrun{23}{-17}{1}\rectrun{20}{-18}{1}\rectrun{21}{-19}{1}\rectrun{18}{-20}{1}\rectrun{19}{-21}{1}\rectrun{16}{-22}{1}
\rectrun{17}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{157,168,185}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-24}{1}\rectrun{42}{-24}{1}\rectrun{44}{-24}{1}\rectrun{46}{-24}{1}\rectrun{41}{-25}{1}\rectrun{43}{-25}{1}\rectrun{45}{-25}{1}
\rectrun{47}{-25}{1}\rectrun{41}{-26}{1}\rectrun{43}{-26}{1}\rectrun{45}{-26}{1}\rectrun{47}{-26}{1}\rectrun{40}{-27}{1}\rectrun{42}{-27}{1}
\rectrun{44}{-27}{1}\rectrun{46}{-27}{1}\rectrun{41}{-28}{1}\rectrun{43}{-28}{1}\rectrun{45}{-28}{1}\rectrun{47}{-28}{1}\rectrun{40}{-29}{1}
\rectrun{42}{-29}{1}\rectrun{44}{-29}{1}\rectrun{46}{-29}{1}\rectrun{40}{-30}{1}\rectrun{42}{-30}{1}\rectrun{44}{-30}{1}\rectrun{46}{-30}{1}
\rectrun{41}{-31}{1}\rectrun{43}{-31}{1}\rectrun{45}{-31}{1}\rectrun{47}{-31}{1}\rectrun{24}{-40}{1}\rectrun{27}{-40}{1}\rectrun{29}{-40}{2}
\rectrun{25}{-41}{2}\rectrun{28}{-41}{1}\rectrun{31}{-41}{1}\rectrun{24}{-42}{1}\rectrun{27}{-42}{1}\rectrun{29}{-42}{2}\rectrun{25}{-43}{2}
\rectrun{28}{-43}{1}\rectrun{31}{-43}{1}\rectrun{24}{-44}{1}\rectrun{27}{-44}{1}\rectrun{29}{-44}{2}\rectrun{25}{-45}{2}\rectrun{28}{-45}{1}
\rectrun{31}{-45}{1}\rectrun{24}{-46}{1}\rectrun{27}{-46}{1}\rectrun{29}{-46}{2}\rectrun{25}{-47}{2}\rectrun{28}{-47}{1}\rectrun{31}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{150,161,180}
\pgfsetfillcolor{cellshade}
\rectrun{25}{-24}{1}\rectrun{24}{-25}{1}\rectrun{27}{-26}{1}\rectrun{26}{-27}{1}\rectrun{29}{-28}{1}\rectrun{28}{-29}{1}\rectrun{31}{-30}{1}
\rectrun{30}{-31}{1}\rectrun{41}{-32}{2}\rectrun{44}{-32}{1}\rectrun{47}{-32}{1}\rectrun{40}{-33}{1}\rectrun{43}{-33}{1}\rectrun{45}{-33}{2}
\rectrun{40}{-34}{1}\rectrun{43}{-34}{1}\rectrun{45}{-34}{2}\rectrun{41}{-35}{2}\rectrun{44}{-35}{1}\rectrun{47}{-35}{1}\rectrun{40}{-36}{1}
\rectrun{43}{-36}{1}\rectrun{45}{-36}{2}\rectrun{41}{-37}{2}\rectrun{44}{-37}{1}\rectrun{47}{-37}{1}\rectrun{41}{-38}{2}\rectrun{44}{-38}{1}
\rectrun{47}{-38}{1}\rectrun{40}{-39}{1}\rectrun{43}{-39}{1}\rectrun{45}{-39}{2}\rectrun{33}{-40}{2}\rectrun{36}{-40}{1}\rectrun{39}{-40}{1}
\rectrun{32}{-41}{1}\rectrun{35}{-41}{1}\rectrun{37}{-41}{2}\rectrun{32}{-42}{1}\rectrun{35}{-42}{1}\rectrun{37}{-42}{2}\rectrun{33}{-43}{2}
\rectrun{36}{-43}{1}\rectrun{39}{-43}{1}\rectrun{32}{-44}{1}\rectrun{35}{-44}{1}\rectrun{37}{-44}{2}\rectrun{33}{-45}{2}\rectrun{36}{-45}{1}
\rectrun{39}{-45}{1}\rectrun{33}{-46}{2}\rectrun{36}{-46}{1}\rectrun{39}{-46}{1}\rectrun{32}{-47}{1}\rectrun{35}{-47}{1}\rectrun{37}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{146,158,177}
\pgfsetfillcolor{cellshade}
\rectrun{26}{0}{4}\rectrun{26}{-1}{4}\rectrun{24}{-2}{2}\rectrun{30}{-2}{2}\rectrun{24}{-3}{2}\rectrun{30}{-3}{2}\rectrun{2}{-24}{2}
\rectrun{2}{-25}{2}\rectrun{0}{-26}{2}\rectrun{0}{-27}{2}\rectrun{0}{-28}{2}\rectrun{0}{-29}{2}\rectrun{2}{-30}{2}\rectrun{2}{-31}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{143,155,175}
\pgfsetfillcolor{cellshade}
\rectrun{30}{-24}{1}\rectrun{31}{-25}{1}\rectrun{28}{-26}{1}\rectrun{29}{-27}{1}\rectrun{26}{-28}{1}\rectrun{27}{-29}{1}\rectrun{24}{-30}{1}
\rectrun{25}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{141,153,174}
\pgfsetfillcolor{cellshade}
\rectrun{33}{-32}{1}\rectrun{32}{-33}{1}\rectrun{35}{-34}{1}\rectrun{34}{-35}{1}\rectrun{37}{-36}{1}\rectrun{36}{-37}{1}\rectrun{39}{-38}{1}
\rectrun{38}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{138,150,171}
\pgfsetfillcolor{cellshade}
\rectrun{34}{-4}{4}\rectrun{34}{-5}{4}\rectrun{32}{-6}{2}\rectrun{38}{-6}{2}\rectrun{32}{-7}{2}\rectrun{38}{-7}{2}\rectrun{6}{-32}{2}
\rectrun{6}{-33}{2}\rectrun{4}{-34}{2}\rectrun{4}{-35}{2}\rectrun{4}{-36}{2}\rectrun{4}{-37}{2}\rectrun{6}{-38}{2}\rectrun{6}{-39}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{135,147,169}
\pgfsetfillcolor{cellshade}
\rectrun{38}{-32}{1}\rectrun{39}{-33}{1}\rectrun{36}{-34}{1}\rectrun{37}{-35}{1}\rectrun{34}{-36}{1}\rectrun{35}{-37}{1}\rectrun{32}{-38}{1}
\rectrun{33}{-39}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{133,147,168}
\pgfsetfillcolor{cellshade}
\rectrun{5}{0}{2}\rectrun{4}{-1}{1}\rectrun{7}{-1}{1}\rectrun{4}{-2}{1}\rectrun{7}{-2}{1}\rectrun{5}{-3}{2}\rectrun{1}{-4}{2}\rectrun{0}{-5}{1}
\rectrun{3}{-5}{1}\rectrun{0}{-6}{1}\rectrun{3}{-6}{1}\rectrun{1}{-7}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{122,136,160}
\pgfsetfillcolor{cellshade}
\rectrun{8}{-8}{1}\rectrun{9}{-9}{1}\rectrun{10}{-10}{1}\rectrun{11}{-11}{1}\rectrun{12}{-12}{1}\rectrun{13}{-13}{1}\rectrun{14}{-14}{1}
\rectrun{15}{-15}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{105,121,148}
\pgfsetfillcolor{cellshade}
\rectrun{16}{-16}{1}\rectrun{17}{-17}{1}\rectrun{18}{-18}{1}\rectrun{19}{-19}{1}\rectrun{20}{-20}{1}\rectrun{21}{-21}{1}\rectrun{22}{-22}{1}
\rectrun{23}{-23}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{75,94,126}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-40}{1}\rectrun{41}{-41}{1}\rectrun{42}{-42}{1}\rectrun{43}{-43}{1}\rectrun{44}{-44}{1}\rectrun{45}{-45}{1}\rectrun{46}{-46}{1}
\rectrun{47}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{73,92,125}
\pgfsetfillcolor{cellshade}
\rectrun{24}{-24}{1}\rectrun{25}{-25}{1}\rectrun{26}{-26}{1}\rectrun{27}{-27}{1}\rectrun{28}{-28}{1}\rectrun{29}{-29}{1}\rectrun{30}{-30}{1}
\rectrun{31}{-31}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{69,89,123}
\pgfsetfillcolor{cellshade}
\rectrun{0}{0}{1}\rectrun{1}{-1}{1}\rectrun{2}{-2}{1}\rectrun{3}{-3}{1}\rectrun{4}{-4}{1}\rectrun{5}{-5}{1}\rectrun{6}{-6}{1}\rectrun{7}{-7}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{64,84,118}
\pgfsetfillcolor{cellshade}
\rectrun{32}{-32}{1}\rectrun{33}{-33}{1}\rectrun{34}{-34}{1}\rectrun{35}{-35}{1}\rectrun{36}{-36}{1}\rectrun{37}{-37}{1}\rectrun{38}{-38}{1}
\rectrun{39}{-39}{1}
\pgfusepath{fill}%
}
\StorePanel{heat-difference}{%
\definecolor{cellshade}{RGB}{248,176,112}
\pgfsetfillcolor{cellshade}
\rectrun{5}{0}{2}\rectrun{4}{-1}{1}\rectrun{7}{-1}{1}\rectrun{4}{-2}{1}\rectrun{7}{-2}{1}\rectrun{5}{-3}{2}\rectrun{1}{-4}{2}\rectrun{0}{-5}{1}
\rectrun{3}{-5}{1}\rectrun{0}{-6}{1}\rectrun{3}{-6}{1}\rectrun{1}{-7}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{249,186,131}
\pgfsetfillcolor{cellshade}
\rectrun{41}{-32}{2}\rectrun{44}{-32}{1}\rectrun{47}{-32}{1}\rectrun{40}{-33}{1}\rectrun{43}{-33}{1}\rectrun{45}{-33}{2}\rectrun{40}{-34}{1}
\rectrun{43}{-34}{1}\rectrun{45}{-34}{2}\rectrun{41}{-35}{2}\rectrun{44}{-35}{1}\rectrun{47}{-35}{1}\rectrun{40}{-36}{1}\rectrun{43}{-36}{1}
\rectrun{45}{-36}{2}\rectrun{41}{-37}{2}\rectrun{44}{-37}{1}\rectrun{47}{-37}{1}\rectrun{41}{-38}{2}\rectrun{44}{-38}{1}\rectrun{47}{-38}{1}
\rectrun{40}{-39}{1}\rectrun{43}{-39}{1}\rectrun{45}{-39}{2}\rectrun{33}{-40}{2}\rectrun{36}{-40}{1}\rectrun{39}{-40}{1}\rectrun{32}{-41}{1}
\rectrun{35}{-41}{1}\rectrun{37}{-41}{2}\rectrun{32}{-42}{1}\rectrun{35}{-42}{1}\rectrun{37}{-42}{2}\rectrun{33}{-43}{2}\rectrun{36}{-43}{1}
\rectrun{39}{-43}{1}\rectrun{32}{-44}{1}\rectrun{35}{-44}{1}\rectrun{37}{-44}{2}\rectrun{33}{-45}{2}\rectrun{36}{-45}{1}\rectrun{39}{-45}{1}
\rectrun{33}{-46}{2}\rectrun{36}{-46}{1}\rectrun{39}{-46}{1}\rectrun{32}{-47}{1}\rectrun{35}{-47}{1}\rectrun{37}{-47}{2}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{106,122,149}
\pgfsetfillcolor{cellshade}
\rectrun{40}{-32}{1}\rectrun{43}{-32}{1}\rectrun{45}{-32}{2}\rectrun{41}{-33}{2}\rectrun{44}{-33}{1}\rectrun{47}{-33}{1}\rectrun{41}{-34}{2}
\rectrun{44}{-34}{1}\rectrun{47}{-34}{1}\rectrun{40}{-35}{1}\rectrun{43}{-35}{1}\rectrun{45}{-35}{2}\rectrun{41}{-36}{2}\rectrun{44}{-36}{1}
\rectrun{47}{-36}{1}\rectrun{40}{-37}{1}\rectrun{43}{-37}{1}\rectrun{45}{-37}{2}\rectrun{40}{-38}{1}\rectrun{43}{-38}{1}\rectrun{45}{-38}{2}
\rectrun{41}{-39}{2}\rectrun{44}{-39}{1}\rectrun{47}{-39}{1}\rectrun{32}{-40}{1}\rectrun{35}{-40}{1}\rectrun{37}{-40}{2}\rectrun{33}{-41}{2}
\rectrun{36}{-41}{1}\rectrun{39}{-41}{1}\rectrun{33}{-42}{2}\rectrun{36}{-42}{1}\rectrun{39}{-42}{1}\rectrun{32}{-43}{1}\rectrun{35}{-43}{1}
\rectrun{37}{-43}{2}\rectrun{33}{-44}{2}\rectrun{36}{-44}{1}\rectrun{39}{-44}{1}\rectrun{32}{-45}{1}\rectrun{35}{-45}{1}\rectrun{37}{-45}{2}
\rectrun{32}{-46}{1}\rectrun{35}{-46}{1}\rectrun{37}{-46}{2}\rectrun{33}{-47}{2}\rectrun{36}{-47}{1}\rectrun{39}{-47}{1}
\pgfusepath{fill}
\definecolor{cellshade}{RGB}{83,102,132}
\pgfsetfillcolor{cellshade}
\rectrun{4}{0}{1}\rectrun{7}{0}{1}\rectrun{5}{-1}{2}\rectrun{5}{-2}{2}\rectrun{4}{-3}{1}\rectrun{7}{-3}{1}\rectrun{0}{-4}{1}\rectrun{3}{-4}{1}
\rectrun{1}{-5}{2}\rectrun{1}{-6}{2}\rectrun{0}{-7}{1}\rectrun{3}{-7}{1}
\pgfusepath{fill}%
}
\StorePanel{detail-square}{%
\definecolor{increase}{RGB}{83,102,132}
\definecolor{decrease}{RGB}{248,176,112}
\signedcell{0}{0}{increase}{+}\signedcell{1}{0}{decrease}{-}\signedcell{2}{0}{decrease}{-}\signedcell{3}{0}{increase}{+}
\signedcell{0}{-1}{decrease}{-}\signedcell{1}{-1}{increase}{+}\signedcell{2}{-1}{increase}{+}\signedcell{3}{-1}{decrease}{-}
\signedcell{0}{-2}{decrease}{-}\signedcell{1}{-2}{increase}{+}\signedcell{2}{-2}{increase}{+}\signedcell{3}{-2}{decrease}{-}
\signedcell{0}{-3}{increase}{+}\signedcell{1}{-3}{decrease}{-}\signedcell{2}{-3}{decrease}{-}\signedcell{3}{-3}{increase}{+}%
}
\StorePanel{detail-pentagram}{%
\definecolor{increase}{RGB}{106,122,149}
\definecolor{decrease}{RGB}{249,186,131}
\signedcell{0}{0}{increase}{+}\signedcell{1}{0}{decrease}{-}\signedcell{2}{0}{decrease}{-}\signedcell{3}{0}{increase}{+}
\signedcell{4}{0}{decrease}{-}\signedcell{5}{0}{increase}{+}\signedcell{6}{0}{increase}{+}\signedcell{7}{0}{decrease}{-}
\signedcell{0}{-1}{decrease}{-}\signedcell{1}{-1}{increase}{+}\signedcell{2}{-1}{increase}{+}\signedcell{3}{-1}{decrease}{-}
\signedcell{4}{-1}{increase}{+}\signedcell{5}{-1}{decrease}{-}\signedcell{6}{-1}{decrease}{-}\signedcell{7}{-1}{increase}{+}
\signedcell{0}{-2}{decrease}{-}\signedcell{1}{-2}{increase}{+}\signedcell{2}{-2}{increase}{+}\signedcell{3}{-2}{decrease}{-}
\signedcell{4}{-2}{increase}{+}\signedcell{5}{-2}{decrease}{-}\signedcell{6}{-2}{decrease}{-}\signedcell{7}{-2}{increase}{+}
\signedcell{0}{-3}{increase}{+}\signedcell{1}{-3}{decrease}{-}\signedcell{2}{-3}{decrease}{-}\signedcell{3}{-3}{increase}{+}
\signedcell{4}{-3}{decrease}{-}\signedcell{5}{-3}{increase}{+}\signedcell{6}{-3}{increase}{+}\signedcell{7}{-3}{decrease}{-}
\signedcell{0}{-4}{decrease}{-}\signedcell{1}{-4}{increase}{+}\signedcell{2}{-4}{increase}{+}\signedcell{3}{-4}{decrease}{-}
\signedcell{4}{-4}{increase}{+}\signedcell{5}{-4}{decrease}{-}\signedcell{6}{-4}{decrease}{-}\signedcell{7}{-4}{increase}{+}
\signedcell{0}{-5}{increase}{+}\signedcell{1}{-5}{decrease}{-}\signedcell{2}{-5}{decrease}{-}\signedcell{3}{-5}{increase}{+}
\signedcell{4}{-5}{decrease}{-}\signedcell{5}{-5}{increase}{+}\signedcell{6}{-5}{increase}{+}\signedcell{7}{-5}{decrease}{-}
\signedcell{0}{-6}{increase}{+}\signedcell{1}{-6}{decrease}{-}\signedcell{2}{-6}{decrease}{-}\signedcell{3}{-6}{increase}{+}
\signedcell{4}{-6}{decrease}{-}\signedcell{5}{-6}{increase}{+}\signedcell{6}{-6}{increase}{+}\signedcell{7}{-6}{decrease}{-}
\signedcell{0}{-7}{decrease}{-}\signedcell{1}{-7}{increase}{+}\signedcell{2}{-7}{increase}{+}\signedcell{3}{-7}{decrease}{-}
\signedcell{4}{-7}{increase}{+}\signedcell{5}{-7}{decrease}{-}\signedcell{6}{-7}{decrease}{-}\signedcell{7}{-7}{increase}{+}%
}
\begin{figure}[p]
\centering
\begingroup
\definecolor{bundle}{RGB}{187,199,208}
\definecolor{selected}{RGB}{48,57,65}
\definecolor{positive}{RGB}{11,84,135}
\definecolor{negative}{RGB}{184,75,12}
\newcommand{\cluster}[5]{%
  \begin{scope}[shift={(#1)}]\pgftransformresetnontranslations
    \def\labdist{.389cm}
    \ifnum#5>0
       \ifnum#5=2
          \draw[draw=selected,fill=white,line width=.52pt] (0,0) circle[radius=.252cm];
          \def\labdist{.458cm}
       \fi
       \draw[draw=selected,line width=.87pt,fill=selected!7] (0,0) circle[radius=.195cm];
       \colorlet{dotink}{selected}
    \else
       \draw[black!78,fill=white,line width=.47pt] (0,0) circle[radius=.195cm];
       \colorlet{dotink}{black}
    \fi
    \ifnum#4=4
      \foreach \i in {45,135,225,315} \fill[dotink] (\i:.099cm) circle[radius=.034cm];
    \else
      \foreach \i in {0,45,...,315} \fill[dotink] (\i:.133cm) circle[radius=.029cm];
    \fi
    \node[font=\footnotesize,inner sep=.2pt,text=dotink] at (#3:\labdist) {$#2$};
  \end{scope}}
\newcommand{\drawbundle}[5]{%
  \ifnum#1=#2 \def\bundleheight{1.32}\else\def\bundleheight{.77}\fi
  \foreach \a in {1,...,\halfsize} \foreach \b in {1,...,\halfsize}
    \draw[#3,line width=\edgewidth] (L#1\a)
       .. controls (-.52,{#1*\bundleheight}) and (.52,{#2*\bundleheight}) .. (R#2\b);
  \path (-1.21,#1) .. controls (-.52,{#1*\bundleheight}) and (.52,{#2*\bundleheight}) .. (1.21,#2)
    node[pos=#4,text=#3,fill=white,inner sep=.3pt,circle,font=\normalsize] {$\boldsymbol{#5}$};}
\newcommand{\signedpair}[4]{%
  \begin{scope}[shift={(#1,-4.85)},xscale=.93,yscale=.77]
    \node[inner sep=0pt] at (0,2.02) {$\ifnum#2=1 U\else W\fi$};
    \node[inner sep=0pt] at (-1.21,2.02) {$#3$};
    \node[inner sep=0pt] at ( 1.21,2.02) {$#4$};
    \ifnum\m=1
      \def\halfsize{2}\def\edgewidth{.72pt}
      \def\indices{1/1/1,1/2/4,-1/1/2,-1/2/3}%
    \else
      \def\halfsize{4}\def\edgewidth{.35pt}
      \def\indices{1/1/2,1/2/3,1/3/5,1/4/8,-1/1/1,-1/2/4,-1/3/6,-1/4/7}%
    \fi
    \foreach \side/\i/\k in \indices {
      \pgfmathsetmacro{\yy}{\side+((\halfsize+1)/2-\i)*.426}
      \coordinate (L\side\i) at (-1.21,\yy);
      \coordinate (R\side\i) at ( 1.21,\yy);
    }
    \ifnum#2=1
      \drawbundle{1}{1}{positive}{.5}{+}
      \drawbundle{-1}{-1}{positive}{.5}{+}
      \drawbundle{1}{-1}{negative}{.31}{-}
      \drawbundle{-1}{1}{negative}{.31}{-}
    \else
      \drawbundle{1}{1}{negative}{.5}{-}
      \drawbundle{-1}{-1}{negative}{.5}{-}
      \drawbundle{1}{-1}{positive}{.31}{+}
      \drawbundle{-1}{1}{positive}{.31}{+}
    \fi
    \foreach \side/\i/\k in \indices {
      \node[endpoint] at (L\side\i) {$\boldsymbol{\ifnum\side=1 +\else -\fi}$};
      \node[endpoint] at (R\side\i) {$\boldsymbol{\ifnum\side=#2 +\else -\fi}$};
      \node[index,left=5.7pt] at (L\side\i) {$\k$};
      \node[index,right=5.7pt] at (R\side\i) {$\k$};
    }
    \ifnum\m=1
      \node[font=\footnotesize,inner sep=0pt] at (0,-2.12) {$\ifnum#2=-1 -\fi (ab)(a'b')$};
    \else
      \node[font=\footnotesize,inner sep=0pt] at (0,-2.12) {$\ifnum#2=-1 -\fi (abc)(a'b'c')$};
    \fi
  \end{scope}}
\definecolor{hotend}{RGB}{4,31,76}
\definecolor{coldend}{RGB}{245,139,46}
\newcommand{\rectrun}[3]{\pgfpathrectangle{\pgfpointxy{#1}{#2}}{\pgfpointxy{#3}{-1}}}
\newcommand{\signedcell}[4]{%
  \fill[#3] (#1,#2) rectangle ++(1,-1);
  \ifstrequal{#3}{increase}{\colorlet{ink}{white}}{\colorlet{ink}{black!90}}%
  \node[text=ink,font=\small,inner sep=0pt] at ({#1+.5},{#2-.5}) {$\boldsymbol{#4}$};}
\newcommand{\panelhead}[3]{%
  \draw[black!34,line width=.32pt] (.1,#1)--(15.7,#1);
  \node[fill=white,inner xsep=6pt,inner ysep=0pt,font=\normalsize] at (7.9,#1)
      {\textbf{(#2)}\enspace #3};}
\newcommand{\showmap}[2]{%
  \begin{scope}
    \DrawPanel{heat-#1}
  \end{scope}
  \foreach \t in {4,16,24,32,40}
     \draw[black!38,line width=.19pt] (\t,0)--(\t,-48) (0,-\t)--(48,-\t);
  \draw[black!60,line width=.4pt] (8,0)--(8,-48) (0,-8)--(48,-8);
  \draw[black!70,line width=.4pt] (0,0) rectangle (48,-48);
  \foreach \t/\g in {2/r_3,6/c_3,12/p_1,20/p_2,28/p_3,36/p_4,44/p_5}{
     \node[idx,above=2.8pt] at (\t,0) {$\g$};
     \node[idx,left=2.65pt] at (0,-\t) {$\g$};
  }
  \ifstrequal{#1}{difference}{}{%
    \draw[common,preaction={draw=white,solid,line width=1.02pt}] (8,0) rectangle (48,-8) (0,-8) rectangle (8,-48);
    \foreach \a/\b/\l in {0/8/{L_{#2}},8/48/{C^{\mathsf T}}}{
      \draw[braceedge] (-4.3,{-.27-\a})--(-5.16,{-.27-\a})
          --(-5.16,{.27-\b})--(-4.3,{.27-\b});
      \node[inner sep=0pt,left=2pt] at (-5.16,{-(\a+\b)/2}) {$\l$};
    }
    \foreach \a/\b/\l in {0/8/{C},8/48/{R_{#2}}}{
      \draw[braceedge] (49.04,{-.27-\a})--(49.9,{-.27-\a})
          --(49.9,{.27-\b})--(49.04,{.27-\b});
      \node[inner sep=0pt,right=2pt] at (49.9,{-(\a+\b)/2}) {$\l$};
    }
  }
  \foreach \i/\j/\l in {4/0/4,0/4/4,40/32/8,32/40/8}
      \draw[changed] (\i,-\j) rectangle ++(\l,-\l);}
\newcommand{\zoomindices}[1]{%
  \draw[changed] (0,0) rectangle (#1,-#1);
  \foreach \k in {1,...,#1}{
     \node[idx,above=2.8pt] at ({\k-.5},0) {$\k$};
     \node[idx,left=2.65pt] at (0,{.5-\k}) {$\k$};
  }}
\begin{tikzpicture}[font=\small,line join=round,line cap=round,
   group/.style={draw=bundle,line width=2.45pt},
   focus/.style={draw=selected,line width=2.9pt},
   index/.style={font=\scriptsize,inner sep=0pt},
   idx/.style={font=\footnotesize,inner sep=0pt},
   braceedge/.style={line width=.45pt,draw=black!70,line cap=butt},
   common/.style={draw=black,line width=.69pt,dash pattern=on 3pt off 1.85pt,line cap=butt},
   changed/.style={draw=black,line width=.84pt},
   endpoint/.style={circle,draw=black!72,fill=white,line width=.42pt,
        inner sep=0pt,minimum size=7.15pt,font=\scriptsize}]
\panelhead{0}{a}{The two blowups and the signs on their edges}
\node at (3.9,-.46) {$K_{3,3}[4]=K_{12,12}$};
\node at (11.9,-.46) {$K_5[8]=K_{8,8,8,8,8}$};
\begin{scope}[shift={(3.9,-2.02)},xscale=1.33,yscale=.64]
  \coordinate (nw) at (-.77,.67); \coordinate (ne) at (.77,.67);
  \coordinate (sw) at (-.77,-.67); \coordinate (se) at (.77,-.67);
  \coordinate (l) at (-1.74,0); \coordinate (r) at (1.74,0);
  \draw[group] (l)--(nw)--(ne)--(r) (ne)--(se)--(sw)--(nw);
  \draw[focus] (l) .. controls (-1.74,2.27) and (1.74,2.27) .. (r);
  \draw[group] (l) .. controls (-1.74,-1.21) and (-.96,-1.60) .. (0,-1.11)
    .. controls (.34,-.95) and (.62,-.81) .. (se);
  \draw[group,preaction={draw=white,line width=5.55pt}]
      (r) .. controls (1.74,-1.21) and (.96,-1.60) .. (0,-1.11)
    .. controls (-.34,-.95) and (-.62,-.81) .. (sw);
  \cluster{nw}{r_1}{127}{4}{0} \cluster{ne}{c_1}{53}{4}{0}
  \cluster{sw}{c_2}{201}{4}{0} \cluster{se}{r_2}{-21}{4}{0}
  \cluster{l}{c_3}{180}{4}{2} \cluster{r}{r_3}{0}{4}{1}
  \node[fill=white,inner sep=1.4pt,text=selected] at (0,1.70) {$j=10$};
\end{scope}
\begin{scope}[shift={(11.9,-2.02)},xscale=1.32,yscale=.64]
  \coordinate (nw) at (-1.43,.68); \coordinate (ne) at (.35,.68);
  \coordinate (sw) at (-1.43,-.68); \coordinate (se) at (.35,-.68);
  \coordinate (r) at (1.68,0);
  \draw[group] (nw)--(ne)--(se)--(sw)--cycle (ne)--(r)--(se);
  \draw[group] (nw)--(se);
  \draw[group,preaction={draw=white,line width=5.55pt}] (ne)--(sw);
  \draw[focus] (nw) .. controls (-1.30,2.24) and (1.68,2.15) .. (r);
  \draw[group] (sw) .. controls (-1.30,-1.79) and (1.68,-1.7) .. (r);
  \cluster{nw}{p_4}{180}{8}{1} \cluster{ne}{p_3}{63}{8}{0}
  \cluster{sw}{p_2}{180}{8}{0} \cluster{se}{p_1}{-32}{8}{0}
  \cluster{r}{p_5}{0}{8}{2}
  \node[fill=white,inner sep=1.35pt,text=selected] at (-.08,1.76) {$j=15$};
\end{scope}
\def\m{1}
\signedpair{2.06}{1}{r_3}{c_3}
\signedpair{5.74}{-1}{r_3}{c_3}
\def\m{2}
\signedpair{10.06}{1}{p_4}{p_5}
\signedpair{13.74}{-1}{p_4}{p_5}
\panelhead{-6.97}{b}{The four rank-one terms of the common block $C$}
\foreach \x/\fname/\lbl in {
 .58/cross-6/{C_6\ (p_1,r_2)},
 3.67/cross-8/{C_8\ (p_2,c_2)},
 6.76/cross-12/{C_{12}\ (p_3,c_1)},
 9.85/cross-14/{C_{14}\ (p_4,r_1)},
 12.99/cross/{C}}{
  \begin{scope}[shift={(\x,-7.69)},x=.063cm,y=.1cm]
    \begin{scope}
      \DrawPanel{\fname}
    \end{scope}
    \foreach \i in {8,16,24,32} \draw[black!45,line width=.23pt] (\i,0)--(\i,-8);
    \draw[black!45,line width=.23pt] (0,-4)--(40,-4);
    \ifdefstring{\fname}{cross}{%
       \draw[common] (0,0) rectangle (40,-8);
    }{%
       \draw[black!80,line width=.4pt] (0,0) rectangle (40,-8);
    }
    \node[inner sep=0pt] at (20,2.95) {$\lbl$};
    \foreach \i/\p in {4/1,12/2,20/3,28/4,36/5}
       \node[idx] at (\i,-10.35) {$p_{\p}$};
  \end{scope}
}
\foreach \y/\v in {-7.89/r_3,-8.29/c_3} \node[idx,left=2.8pt] at (.58,\y) {$\v$};
\foreach \x in {3.385,6.475,9.565} \node at (\x,-8.09) {$+$};
\node at (12.675,-8.09) {$=$};
\panelhead{-9.2}{c}{The two centered matrices}
\foreach \x/\name/\sgn in {1.44/U/+,9.44/W/-}{
   \begin{scope}[shift={(\x,-10.34)},x=.11cm,y=.11cm]
      \node[inner sep=0pt,font=\normalsize] at (24,6.1) {$\name-\tfrac12 J_{48}$};
      \expandafter\showmap\expandafter{\name}{\sgn}
   \end{scope}
}
\panelhead{-16.10}{d}{The difference and its two nonzero blocks above the diagonal}
\begin{scope}[shift={(1.02,-17.19)},x=.089cm,y=.089cm]
  \node[inner sep=0pt,font=\normalsize] at (24,7.3) {$U-W$};
  \showmap{difference}{}
\end{scope}
\begin{scope}[shift={(6.66,-17.19)},x=.844cm,y=.844cm]
  \node[inner sep=0pt] at (2,.77) {$r_3\times c_3$};
  \DrawPanel{detail-square}
  \zoomindices{4}
  \node[inner sep=0pt] at (2,-4.495) {$\pm15/1024$};
\end{scope}
\begin{scope}[shift={(11.6,-17.19)},x=.422cm,y=.422cm]
  \node[inner sep=0pt] at (4,1.54) {$p_4\times p_5$};
  \DrawPanel{detail-pentagram}
  \zoomindices{8}
  \node[inner sep=0pt] at (4,-8.99) {$\pm45/4096$};
\end{scope}
\begin{scope}[shift={(7.9,-21.96)}]
    \shade[left color=coldend,right color=white] (-4.7,0) rectangle (0,.22);
    \shade[left color=white,right color=hotend] (0,0) rectangle (4.7,.22);
    \draw[black!55,line width=.32pt] (-4.7,0) rectangle (4.7,.22);
    \foreach \x/\v in {-4.7/{-1/32},-2.35/{-1/128},0/0,2.35/{1/128},4.7/{1/32}}{
       \draw[black!65,line width=.37pt] (\x,0)--++(0,-.07);
       \node[idx,below=3.3pt] at (\x,0) {$\v$};
    }
\end{scope}
\end{tikzpicture}
\endgroup%
\caption{The graphons $U$ and $W$. Panel (b) uses indices $6,8,12,14$. The two cycles share labels $3,4,5,11$. In (c), solid and dashed boxes mark the blocks in (a) and (b), respectively, and their transposes. Panels (b)--(d) use a signed square-root scale with blue for positive and orange for negative values.}
\label{fig:construction}
\end{figure}

\clearpage
\begingroup
\fontsize{9}{10.35}\selectfont
\setlength{\parskip}{0pt}

\endgroup
\end{document}